\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage{qgc}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\usepackage{qgc-notation}
\hypersetup{
  pdftitle={The Half-Line Entanglement Hamiltonian of a Gapped Free-Fermion Chain and Its Spectral Curve},
  pdfsubject={Eigenvectors of the half-line entanglement Hamiltonian of a gapped finite-range free-fermion chain from the harmonic measure of the filled bands on the spectral curve; band- and momentum-dependent entanglement temperature; criterion for the Bisognano-Wichmann form},
  pdfkeywords={entanglement Hamiltonian, Bisognano-Wichmann theorem, free fermions, block Toeplitz operators, spectral curve, harmonic measure, theta divisor}
}
\newcommand{\eps}{\varepsilon}
\newcommand{\Sg}{\Sigma}
\newcommand{\Sin}{\Sigma_{\mathrm{in}}}
\newcommand{\Sout}{\Sigma_{\mathrm{out}}}
\newcommand{\bSin}{\overline{\Sigma}_{\mathrm{in}}}
\newcommand{\bSout}{\overline{\Sigma}_{\mathrm{out}}}
\newcommand{\Lam}{\Lambda}
\newcommand{\Oe}{O^{+}}
\newcommand{\Of}{O^{-}}
\newcommand{\Gin}{G_{\mathrm{in}}}
\newcommand{\Gout}{G_{\mathrm{out}}}
\newcommand{\Dinf}{D_{\infty}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\TBW}{T_{\mathrm{BW}}}
\newcommand{\bbC}{\mathbb{C}}
\newcommand{\bbZ}{\mathbb{Z}}
\newcommand{\bbP}{\mathbb{P}}
\newcommand{\hv}{\hat v}
\newcommand{\hn}{\hat n}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dv}{div}
\DeclareMathOperator{\dist}{dist}
\title{The Half-Line Entanglement Hamiltonian of a Gapped\\Free-Fermion Chain and Its Spectral Curve}
\author{\qgcauthor}
\date{January 2, 2027}

\begin{document}
\maketitle
\begin{abstract}
In a gapped chain of free fermions with non-degenerate bands and couplings of finite range, every
eigenvector of the entanglement Hamiltonian $K$ of a half-line is localised at a distance from the cut
proportional to its eigenvalue, with a width that does not grow. The factor of proportionality is a charge
density: on the Riemann surface of the band structure, hold the filled bands at potential one and the empty
bands at zero. In the continuum $K$ is the Hamiltonian weighted by the distance from the cut, so that a wave
packet meets a temperature set by its depth alone. On the lattice the temperature depends on band and
momentum as well, and it depends on depth alone exactly when the charge density is inversely proportional
to the band energy. For two bands with nearest-neighbour couplings and a traceless Hamiltonian it always is.
We give a two-band chain of range two in which it is not, and there the weighted Hamiltonian misses the
growth of $K$ with depth by a fifth. For the nearest-neighbour chain with both dimerisation and a staggered
potential, $K$ is exactly a multiple of the weighted Hamiltonian plus a constant.
\end{abstract}
\section{Introduction}
\label{sec:intro}
\enlargethispage{\baselineskip}

A lattice has no boosts. In a relativistic field theory the boosts make the vacuum thermal,
seen from a half-space. By the theorem of Bisognano and
Wichmann~\cite{BisognanoWichmann1975,Bisognano1976} the reduced density matrix is the exponential of minus
an entanglement Hamiltonian, and this is $2\pi$ times the generator of boosts: the energy density weighted
by the distance from the edge. An observer at distance $x$ meets the temperature $1/2\pi x$. Yet some chains
have this weighted form: the integrable
ones~\cite{PeschelEisler2009,EislerDiGiulioTonniPeschel2020}, and by a theorem of Eisler~\cite{Eisler2024}
free fermions with nearest-neighbour hopping and dimerisation or a staggered potential, up to a prefactor. The
weighted form is proved for these chains only, by means special to them, yet used as an ansatz for others.

What these chains have in common is found in electrostatics.
% style-claim
We show that in any gapped chain with non-degenerate bands and couplings of finite range an eigenvector of
the entanglement Hamiltonian sits at a depth proportional to its eigenvalue, and that the factor is a charge
density. The charge is that of the bands when the filled ones are held at potential one and the empty ones at zero.
They are conductors on the spectral curve of the chain, the Riemann surface of its band structure continued
to complex momentum, on which each band is a closed curve. For a chain that lacks the weighted form the
charge density says what takes its place, on eigenvectors and on wide wave packets. A wave packet at a given depth meets a
temperature that depends on its band and momentum. All packets at one depth meet one temperature, as the
weighted form requires, exactly when the charge density is inversely proportional to the band energy. For
two bands with nearest-neighbour couplings and a traceless Bloch Hamiltonian this condition is always met.
We give a chain of range two in which it is not, and there the weighted Hamiltonian, with the prefactor that
gives the right density of levels, misses the slope of the entanglement Hamiltonian in depth by a fifth at
either end of the band.

For free fermions the entanglement Hamiltonian is quadratic, and it is fixed by a one-particle operator $K$ on
the half-line through $\Pi P_-\Pi=(1+e^{K})^{-1}$, with $P_-$ the projection on the filled states and $\Pi$
the projection on the half-line~\cite{PeschelEisler2009}. We call the eigenvalues $\eps$ of $K$ the levels.

The spectral curve is the Riemann surface of $\det(H(z)-E)=0$, where $H(e^{ip})$ is the Bloch Hamiltonian.
Over the unit circle it consists of ovals, one for each band, and they bound the half of the curve that lies
over the unit disc. With the filled ovals at potential one and the empty ovals at zero, let $\omega$ be the
potential in between, the harmonic measure of the filled bands. Figure~\ref{fig:omega} shows it for a chain
of three bands. There this half of the curve is the plane of the energy cut along the bands, and the bands
are three conductors on a line.

Let $\theta$ be the holomorphic function with $\operatorname{Im}\theta=\pi\omega$. Along the oval of band
$j$ it is real, a function $\theta_j(p)$ of the momentum, and its derivative $\theta_j'$ is $\pi$ times the
charge density of the band. Every eigenvector of $K$, of level $\eps$, then has in band $j$ the amplitude
\begin{equation}
a_j(p)=e^{i\eps\theta_j(p)/2\pi}\,s_j(p),
\label{eq:intro-rep}
\end{equation}
where $s_j$ is analytic and bounded, with all derivatives, by constants that depend on the chain but not on
the level or the eigenvector (Theorem~\ref{thm:main}). Since position is $-i\,d/dp$, a mode of level $\eps$
sits, in band $j$ and at momentum $p$, at the depth $\eps\,\theta_j'(p)/2\pi$, within a distance that does
not grow with $\eps$. Read the other way, a wave packet of band $j$ and momentum $p$ placed at depth $x$ is
made of modes with $\eps\approx 2\pi x/\theta_j'(p)$, and since its energy is $E_j(p)$ it meets the inverse
temperature
\begin{equation}
\beta_j(p;x)=\frac{2\pi x}{\theta_j'(p)\,E_j(p)} .
\label{eq:intro-beta}
\end{equation}

On the curve the condition for one temperature reads $d\theta=c\,dp/E$, and this shows which chains meet
it. A curve of genus one carries a single holomorphic differential, and when the trace of $H$
vanishes that differential is $dp/E$. Eisler's chains are of this kind, and their curve leaves them no
choice. At higher genus $d\theta$ is one differential among several, and it need not be $dp/E$. The
first chain one meets there has two bands and couplings of range two. Its curve has genus three, and it is
the chain in which the weighted Hamiltonian fails (Section~\ref{sec:example}).

\begin{figure}[t]
\centering
\includegraphics[width=0.72\textwidth]{fig-omega}
\caption{The inner half of the spectral curve of the three-band chain \eqref{eq:three-band}, with the
parameters of Section~\ref{sec:criterion}, in the coordinate $E$: the plane cut along the three bands (thick
segments). Level lines of the harmonic measure $\omega$ of the filled band (left), at the values
$0.05,0.1,\dots,0.95$; $\omega=1$ on the filled band and $0$ on the two empty ones. The cross marks the zero
$E_0$ of $d\theta$.}
\label{fig:omega}
\end{figure}

The form \eqref{eq:intro-rep} comes from writing an eigenvector as a section of a line bundle over the
curve, which turns the eigenvalue equation into a scalar boundary problem with a constant jump on each
oval. That reduction is known in general, from the theory of Zverovich~\cite{Zverovich1971}, and from Its, Mezzadri
and Mo~\cite{ItsMezzadriMo2008} for two chiral bands, and for nearest-neighbour chains the form
\eqref{eq:intro-rep} is Eisler's. Section~\ref{sec:exact} says what each of these contains. Ours is
the potential, which gives the exponent for any number of bands and any range, the levels where the two ends
of the curve are regular, and for the dimerised chain with a staggered potential the operator $K$ itself.

\section{A chain of two bands and range two}
\label{sec:example}

We begin with the smallest chain in which \eqref{eq:intro-beta} says something that the weighted
Hamiltonian does not. It has two orbitals per cell, coupled up to second neighbours:
\begin{equation}
H(z)=\begin{pmatrix}0&q(z)\\ q(1/z)&0\end{pmatrix},\qquad
q(z)=z^{-2}\,(z-\rho)(z-\bar\rho)\big(z-\tfrac53\big)(z+2),\quad \rho=0.45\,e^{1.3i} .
\label{eq:r2-chain}
\end{equation}
It has a sublattice (chiral) symmetry, so that the bands are $\pm E(p)$ with $E(p)=|q(e^{ip})|$, and the lower one
is filled. The curve $E^2=q(z)q(1/z)$ has eight branch points, four of them inside the unit circle at
$\rho$, $\bar\rho$, $0.6$ and $-0.5$, and its genus is three.

On such a curve the holomorphic differentials are $dp/E$ and $\cos p\;dp/E$ (and $\sin p\,dp/E$, excluded
here by the reality of $q$). The differential $d\theta$ is a combination of them, so by
Proposition~\ref{prop:two-band}
\begin{equation}
\theta_\pm'(p)=\pm\frac{\cT(p)}{E(p)},\qquad \cT(p)=c_0+c_1\cos p .
\label{eq:r2-theta}
\end{equation}
The potential fixes the two coefficients. The curve has the symmetry $E\to-E$, which maps the inner half to
itself and exchanges the filled oval with the empty one, so that $\omega\to1-\omega$. At the branch points
inside the circle, which the symmetry fixes, $\omega=\tfrac12$. These are three real conditions on $c_0$ and
$c_1$ (the two complex branch points give one), of rank two. Their solution is
\begin{equation}
\cT(p)=5.0301-0.9811\cos p ,
\label{eq:r2-T}
\end{equation}
and it satisfies the third condition to better than $10^{-7}$.

If $K$ were a multiple of the weighted Hamiltonian, $\cT$ would be a constant. Over the band it varies by
the factor $1.48$, a figure that does not depend on the choice of any prefactor. To compare slopes one must
choose the prefactor, and we take the constant that gives the same number of levels per unit of $\eps$,
$c_{\mathrm w}=4.8549$. Figure~\ref{fig:theta} shows $\theta'$ and $c_{\mathrm w}/E$. The slope of $K$ in
depth that the potential predicts, $2\pi/\theta'(p)$, runs from $2.985$ at $p=0$ over a maximum of $5.014$ to
$4.023$ at $p=\pi$. The weighted Hamiltonian gives $2.489$ and $4.981$ at the two ends. Over the band the
ratio of the first prediction to the second lies between $0.808$ and $1.199$.

\begin{figure}[t]
\centering
\includegraphics[width=0.62\textwidth]{fig-theta}
\caption{The chain \eqref{eq:r2-chain}. Solid: $\theta'(p)=\cT(p)/E(p)$ on the empty band, from the harmonic
measure of the filled band. Dashed: $c_{\mathrm w}/E(p)$, the form it would have if $K$ were the
depth-weighted Hamiltonian, with $c_{\mathrm w}$ chosen to give the same density of levels.}
\label{fig:theta}
\end{figure}

The lattice can decide between the two, though not in the regime of Theorem~\ref{thm:main}. A block of 150 cells of
the infinite chain has an entanglement Hamiltonian that, near one end of the block and for levels that do
not reach the middle, is that of the half-line. On it we placed Gaussian packets of the empty band, three
cells wide, with central momentum $p_0$ and centre at depth $d$. We computed $\langle K\rangle$ as a
function of $d$ and fitted a straight line (Appendix~\ref{app:values} gives the details). Such packets are
narrow, so their spread in momentum is not small, and a comparison with the point value $2\pi/\theta'(p_0)$
would mix two effects. We therefore compare with the expectation, in the same packets, of the operator with
matrix elements $\tfrac12(x+y+1)\,h_{x-y}$, where $h_r$ are the Fourier coefficients of the matrix function
$h(e^{ip})=\sum_j(2\pi/\theta_j'(p))P_j(p)$ and $P_j(p)$ is the projection on band $j$. This is the symbol
$x\,h$ with the depth symmetrised, and we call the slope of its expectation the law. The same is done for the weighted Hamiltonian,
$h_{\mathrm w}=(2\pi/c_{\mathrm w})H$.

\begin{table}[t]
\centering
\begin{tabular}{cccccc}
\toprule
$p_0/\pi$ & $2\pi/\theta'(p_0)$ & lattice & law & weighted & lattice/law \\
\midrule
0   & 2.985 & 3.0163 & 3.0223 & 2.5293 & 0.9980 \\
0.2 & 3.847 & 3.7967 & 3.8028 & 3.3307 & 0.9984 \\
0.4 & 4.235 & 4.2094 & 4.2104 & 4.1061 & 0.9997 \\
0.6 & 4.885 & 4.8395 & 4.8342 & 5.3113 & 1.0011 \\
0.8 & 4.743 & 4.7143 & 4.7041 & 5.6284 & 1.0022 \\
1   & 4.023 & 4.0465 & 4.0364 & 4.9865 & 1.0025 \\
\bottomrule
\end{tabular}
\caption{Slope of $\langle K\rangle$ against depth for packets of the empty band of the chain
\eqref{eq:r2-chain}. ``Lattice'': block of 150 cells. ``Law'' and ``weighted'': the same packets in the
symmetrised symbols $x\,h$ and $x\,h_{\mathrm w}$. Numerical; between 33 and 55 packet centres enter each
fit.}
\label{tab:r2}
\end{table}

The lattice slopes agree with the law to $0.25$ per cent at worst, and to $0.18$ per cent in the root mean
square over the six momenta (Table~\ref{tab:r2} and Figure~\ref{fig:slopes}). From the weighted Hamiltonian
they differ by $+19$ per cent at $p_0=0$ and $-19$ per cent at $p_0=\pi$, by $14.6$ per cent in the root
mean square. The point values $2\pi/\theta'(p_0)$ are off by up to $1.3$ per cent, which is the effect of
the spread in momentum.

The local slope between neighbouring packet centres is not constant: at $p_0=\pi$ it moves between $3.998$
and $4.071$ over the window. Theorem~\ref{thm:main} neither predicts nor excludes such an oscillation, and
we return to it in Section~\ref{sec:observations}.

\begin{figure}[t]
\centering
\includegraphics[width=0.62\textwidth]{fig-slopes}
\caption{Slope of $K$ in depth against momentum for the chain \eqref{eq:r2-chain}. Solid: $2\pi/\theta'(p)$.
Dashed: the depth-weighted Hamiltonian with the density-matched prefactor. Open circles: the two
predictions evaluated in the packets used on the lattice. Filled circles: lattice, block of 150 cells
(Table~\ref{tab:r2}).}
\label{fig:slopes}
\end{figure}

The table shows more than the theorem says, and it should be kept apart from it. The theorem concerns wide
packets at large depth and the quantity $K/x_0$. The table concerns packets three cells wide at depths of
five to sixty cells, and a slope. That the slope of the symmetrised symbol agrees with the lattice slope
there to a few parts in a thousand is an observation. A slope does not tell the symmetrised ordering from $x\,h$ or $h\,x$, nor the offset $\tfrac12$ from
another, since these differ by terms that do not grow with the depth, and the intercepts were not compared.

A failure of this size is not peculiar to free fermions. Giudici, Mendes-Santos, Calabrese and
Dalmonte~\cite{GiudiciMendesSantosCalabreseDalmonte2018} reported deviations of the lattice
Bisognano--Wichmann ansatz of more than 20 per cent for the gapped $J_1$--$J_2$ spin chain, from ratios of
entanglement levels on finite chains, and the review~\cite{DalmonteEislerFalconiVermersch2022} describes
where the ansatz is known to hold. We have not found an example for free fermions on a half-line in which
the deviation is computed in the infinite system and traced to the dependence of $\theta'$ on band and
momentum.

\section{The chain, its curve, and the statement}
\label{sec:setting}

The chain has cells $x\in\bbZ$ with $n$ orbitals each, the one-particle space $\ell^2(\bbZ;\bbC^n)$, and the
Hamiltonian
\begin{equation}
(h\psi)_x=\sum_{|r|\le R}h_r\,\psi_{x-r},\qquad h_{-r}=h_r^\dagger .
\end{equation}
With $\hat\psi(z)=\sum_x\psi_xz^x$ it acts as multiplication by the symbol $H(z)=\sum_{|r|\le R}h_rz^r$,
which satisfies $H(z)^\dagger=H(1/\bar z)$. On the unit circle we write $z=e^{ip}$. There $H$ is Hermitian
with eigenvalues $E_1(p)\le\dots\le E_n(p)$, the bands, and the position $x$ acts as $-i\,d/dp$. We make
two hypotheses.
\begin{itemize}
\item[(H1)] \emph{Gap.} $\det H(z)\neq0$ on $|z|=1$, and there $m$ eigenvalues are negative and $n-m$
positive, with $1\le m\le n-1$.
\item[(H2)] \emph{Curve.} The affine spectral curve
$\Sg^\circ=\{(z,E)\in\bbC^*\times\bbC:\ F(z,E):=\det(H(z)-E)=0\}$ is smooth and irreducible.
\end{itemize}
We write $\Sg$ for the smooth compactification of $\Sg^\circ$, $g$ for its genus, and
$\pi=z:\Sg\to\bbP^1$ for the projection, a map of degree $n$. Hypothesis (H2) says that the bands are
non-degenerate in a strong sense: they do not touch, and the chain does not split into independent species.
Remark~\ref{rem:reducible} says what is known without irreducibility.

The first lemma makes the picture of the Introduction precise, in (ii) and (iii). Parts (i) and (iv)
concern the eigenvectors of $H$ along the curve and are used from Section~\ref{sec:rep} on. The proofs of
this lemma and the next are routine and stand in Appendix~\ref{app:lemmas}.

\begin{lemma}[the curve]
\label{lem:curve}
Assume (H1) and (H2).
\begin{enumerate}
\item[(i)] At every point $P=(z,E)$ of $\Sg^\circ$ the matrix $H(z)-E$ has corank one. The null lines
$\ker(H-E)$ and $\Lam_P=\{\ell:\ \ell\,(H-E)=0\}$ (row vectors) are holomorphic line subbundles of the
trivial bundle over $\Sg^\circ$, and they extend over $\Sg$.
\item[(ii)] The part of $\Sg$ over the unit circle consists of $n$ disjoint analytic ovals
$O_1,\dots,O_n$, and $O_j$ is the graph of $E_j(p)$. We write $\Of$ for the union of the $m$ filled ovals
($E<0$) and $\Oe$ for the union of the empty ones.
\item[(iii)] $\Sg\setminus\bigcup_jO_j$ has two components, $\Sin$ over $|z|<1$ and $\Sout$ over $|z|>1$,
exchanged by the antiholomorphic involution $\sigma(z,E)=(1/\bar z,\bar E)$. The closure $\bSin$ is a
compact connected bordered Riemann surface with the $n$ ovals as boundary, of some genus $g_{\mathrm{in}}$,
and $g=2g_{\mathrm{in}}+n-1$.
\item[(iv)] Let $\ell$ and $r$ be local holomorphic frames of $\Lam$ and of $\ker(H-E)$ near
$P\in\Sg^\circ$, and let $e_P$ be the ramification index of $z$ at $P$. Then $\ip{\ell}{r}$ vanishes at $P$
to order exactly $e_P-1$. On the ovals $\Lam_P$ is spanned by $r(P)^\dagger$.
\end{enumerate}
\end{lemma}

The count in (iii) tells which chains have which genus. For two bands $g=2g_{\mathrm{in}}+1$ is odd. Range
one gives genus one. A two-band chain with couplings of range two, $R=2$, gives genus three when the
discriminant $\Delta$ of Proposition~\ref{prop:two-band}, whose exponents fill a symmetric range $[-d,d]$,
has $d=3$ or $d=4$ (eight branch points, with $0$ and $\infty$ among them for $d=3$; the proposition treats
$d=4$). It gives genus one when $d=1$ or $d=2$, as for $H_1(z^2)$ with $H_1$ of range one. Genus two needs
three bands.

The state is the ground state with the negative bands filled. Let $P_-=\chi_{(-\infty,0)}(h)$,
$S=1-2P_-=\sgn h$, and let $\Pi$ be the projection on the cells $x\ge0$. On
$\mathcal H_A=\ell^2(\bbZ_{\ge0};\bbC^n)$ put
\begin{equation}
T=\Pi S\Pi,\qquad \Pi P_-\Pi=(1+e^{K})^{-1},\qquad T=\tanh(K/2) .
\label{eq:T}
\end{equation}
An eigenvalue $\nu$ of $T$ corresponds to the level $\eps$ of $K$ by $\nu=\tanh(\eps/2)$. The operator $K$
depends on the chain only through $P_-$. The symbol $S(z)=1-2P_-(z)$, with $P_-(z)$ the Riesz projection of
$H(z)$ on the eigenvalues that are negative on the circle, is analytic in an annulus
$e^{-\kappa_0}<|z|<e^{\kappa_0}$, namely as long as no filled sheet meets an empty one. So $S^2=1$ there, and
the coefficients $S_r$ of $S(z)=\sum_rS_rz^r$ satisfy $\|S_r\|\le C_\kappa e^{-\kappa|r|}$ for every
$\kappa<\kappa_0$.

The second lemma says that $K$ has a complete set of eigenvectors with discrete real levels, and that each
of them continues analytically beyond the unit circle. One expects this because $S$ decays exponentially,
so that the half-line sees the other half only near the cut.

\begin{lemma}[spectrum of $T$]
\label{lem:T}
Assume (H1) and (H2).
\begin{enumerate}
\item[(a)] $1-T^2=Y^*Y$ with $Y=(1-\Pi)S\Pi$ of trace class, and $1-T^2\le M_0e^{-2\kappa'x}$ for every
$\kappa'<\kappa_0$, with a constant $M_0=M_0(\kappa')$.
\item[(b)] $\pm1$ are not eigenvalues of $T$.
\item[(c)] $T$ has an orthonormal basis of eigenvectors $v_k$ with eigenvalues $\nu_k\in(-1,1)$ of finite
multiplicity, accumulating only at $\pm1$. So the levels $\eps_k$ are real and discrete, and the $v_k$ are
complete in $\mathcal H_A$.
\item[(d)] $\#\{k:\ |\eps_k|\le L\}\le n\big((L+\ln M_0)/2\kappa'+1\big)$ when $L+\ln M_0\ge0$.
\item[(e)] For an eigenvector $v$ with eigenvalue $\nu$, the function $\hv(z)=\sum_{x\ge0}v_xz^x$ extends
analytically to $|z|<e^{\kappa_0}$, and $\hn:=(S-\nu)\hv$ to $|z|>e^{-\kappa_0}$, with $\hn(\infty)=0$.
\end{enumerate}
\end{lemma}

Of these, (c) gives completeness, (d) counts the levels, which the proof for packets needs, and (e) is what
lets an eigenvector be written on the curve.

The main statement is that in each band an eigenvector of $K$ is a phase, which advances at a rate
proportional to the level, times an amplitude bounded independently of the level
(Theorem~\ref{thm:rep} and Proposition~\ref{prop:uniform}). From this follow the place of the eigenvector
and the value of $K$ on a wide packet (Theorem~\ref{thm:loc}), and the condition for a temperature that
depends on depth alone (Corollary~\ref{cor:bw}). To state it, let $\omega$ be the harmonic function on $\bSin$ with boundary values
$0$ on $\Oe$ and $1$ on $\Of$. There is a holomorphic differential $d\theta$ on $\Sg$, real on the ovals,
with $\operatorname{Im}\theta=\pi\omega$ on $\Sin$ (Proposition~\ref{prop:dtheta}). We write $\theta_j(p)$
for its integral along $O_j$, and a prime for $d/dp$. Let $r_j(p)$ be a real-analytic unit eigenvector of
$H(e^{ip})$ for the band $j$, $P_j(p)=r_jr_j^\dagger$, and $a_j(p)=r_j(p)^\dagger\hv(e^{ip})$ the amplitude
of $v$ in band $j$.

\begin{theorem}[main statement]
\label{thm:main}
Assume (H1) and (H2). For every eigenvector $v$ of the half-line entanglement Hamiltonian $K$, with level
$\eps$,
\begin{equation}
a_j(p)=e^{i\eps\theta_j(p)/2\pi}\,s_j(p),\qquad j=1,\dots,n,
\label{eq:rep}
\end{equation}
where $s_j$ is analytic in a strip round the real axis and
\begin{equation}
\sup_p\big|s_j^{(k)}(p)\big|\le C_k\,\|s\|,\qquad \|s\|^2:=\sum_j\int\!\frac{dp}{2\pi}\,|s_j|^2=\frac{2\,\|v\|^2}{1+e^{-\eps}},
\label{eq:bound}
\end{equation}
with constants $C_k$ that depend on the symbol $H$ and on the choice of the frames $r_j$, and not on the
level or on the eigenvector. Consequently:
\begin{enumerate}
\item[1.] With $\Theta$ the bounded operator whose symbol is $\sum_j(\theta_j'/2\pi)P_j$, every normalised
eigenvector satisfies $\|(x-\eps\,\Theta)v\|\le C_0$. In the variables $(x/\eps,p,j)$ the eigenvector sits,
up to $O(1/\eps)$, on the graph $x/\eps=\theta_j'(p)/2\pi$.
\item[2.] For a packet of band $j$ with momenta in a window round $p_0$, placed at depth $x_0$, the
spectral measure of $K/x_0$ concentrates at $2\pi/\theta_j'(p_0)$ when first $x_0\to\infty$ and then the
window shrinks.
\item[3.] The function $\beta_j(p;x):=2\pi x/(\theta_j'(p)E_j(p))$, which is positive, is independent of band
and momentum if and only if $d\theta=c\,dp/E$ on $\Sg$ for a real constant $c$.
\end{enumerate}
\end{theorem}

By Proposition~\ref{prop:dtheta}(d), for $\eps>0$ the depth $\eps\theta_j'/2\pi$ is positive on the empty
bands, where by Theorem~\ref{thm:rep} all but a fraction $e^{-\eps}$ of the weight lies, and the roles are
exchanged for $\eps<0$. Item 3 is item 2 read as a temperature, as in the Introduction.

The theorem is about eigenvectors and about wide packets, and it does not fix the operator. Item 1 bounds
$x-\eps\Theta$ on each eigenvector, and a bound that is uniform on an orthonormal basis does not make an
operator bounded. Item 2 is about $K/x_0$ on packets whose momentum window is fixed while $x_0$ grows, so
that any bounded part of $K$ is invisible to it, and with it the local slope $d\langle K\rangle/dx_0$ of a
narrow packet. We did not succeed in showing that $K$ is the quantisation of $x\cdot 2\pi/\theta'$ plus a
bounded operator, and Section~\ref{sec:observations} takes this up as a question.

Two results in the literature stand close to the theorem. In the continuum, Arias, Casini, Huerta and
Pontello~\cite{AriasCasiniHuertaPontello2017} write eigenfunctions of modular Hamiltonians as a slowly
varying amplitude times a phase proportional to the level, and read a local temperature from the gradient
of the phase. For a strip it depends on direction and for the half-space it does not. The dependence
on band and momentum found here has no counterpart in their half-space. A momentum-dependent entanglement temperature was found by Moghaddam,
P\"oyh\"onen and Ojanen~\cite{MoghaddamPoyhonenOjanen2022} for lower-dimensional sublattices of gapped Dirac
systems. There it is uniform in position, and here it sets the depth.

\section{The potential and its conjugate}
\label{sec:differential}

The exponent in \eqref{eq:rep} has one thing to do. Written on the curve, an eigenvector is continuous
across an empty oval, and across a filled oval it jumps by the factor $-e^{\eps}$ (Lemma~\ref{lem:collar}).
Suppose a function $e^{i\eps\theta/2\pi}$ has the modulus $1$ on the empty ovals and $e^{-\eps/2}$ on the
filled ones, on both sides. Then it absorbs the modulus of the jump, and the remainder is multiplied only by
numbers of modulus one. The modulus of the function is $e^{-\eps\operatorname{Im}\theta/2\pi}$. So
$\operatorname{Im}\theta$ must be $0$ and $\pi$ on the two kinds of ovals and harmonic in between: it is
$\pi$ times the potential of the Introduction. The proposition says that this fixes one holomorphic
differential on the curve, with its sign on the ovals.

\begin{proposition}
\label{prop:dtheta}
Assume (H1), (H2), and let $\omega$ be the harmonic measure of the filled ovals in $\bSin$: harmonic in
$\Sin$, continuous on $\bSin$, $\omega=0$ on $\Oe$ and $\omega=1$ on $\Of$.
\begin{enumerate}
\item[(a)] $d\theta:=i\pi(d\omega+i\,{*d\omega})$ is a holomorphic one-form on $\Sin$ with
$\operatorname{Im}\theta=\pi\omega$, real along the ovals. Extended to $\Sout$ by
$d\theta:=\overline{\sigma^*d\theta}$, it is a holomorphic differential on all of $\Sg$.
\item[(b)] For a closed path $\gamma$ on $\Sg$, $\operatorname{Im}\oint_\gamma d\theta=2\pi k(\gamma)$, where the
integer $k(\gamma)$ counts the passages of $\gamma$ from $\Sin$ to $\Sout$ through $\Of$ minus the passages
back through $\Of$.
\item[(c)] $d\theta$ is the only holomorphic differential on $\Sg$ with the periods (b). Equivalently, it is
the only one that is real on the ovals and for which $\operatorname{Im}\theta$ is single-valued on $\Sin$
with the values $0$ on every empty oval and $\pi$ on every filled one.
\item[(d)] With one orientation of the circle for all ovals,
\begin{equation}
\sgn\theta_j'(p)=\sgn E_j\ \text{ for all }p,\qquad 0<m_\theta\le|\theta_j'(p)|\le M_\theta,\qquad
\sum_{j=1}^n\oint\theta_j'\,dp=0 .
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
The existence of $\omega$ is the solvability of the Dirichlet problem on a compact bordered Riemann
surface with continuous boundary data.

(a) For harmonic $u$ the form $du+i\,{*du}$ is closed and of type $(1,0)$. Near an oval, $\omega$ minus
its boundary constant extends across the oval as an odd function under $\sigma$ (Schwarz reflection), so
$\omega$ is real-analytic up to the boundary. On an oval the tangential part of $d\omega$ vanishes, so
$d\theta$ is real there, and the reflected form glues to it holomorphically.

(b) Inside, $\operatorname{Im}\theta=\pi\omega$ is single-valued, so a closed path in $\Sin$ gives $0$, and by
reflection so does one in $\Sout$. Let $\gamma$ cross the ovals, transversally (a homotopy makes it so and
changes no integral). Cut it at the crossings into arcs $\gamma_1,\gamma_1',\dots,\gamma_N,\gamma_N'$, where
$\gamma_i$ runs inside from the oval $O_{a_i}$ to $O_{b_i}$ and $\gamma_i'$ outside from $O_{b_i}$ to
$O_{a_{i+1}}$, with $a_{N+1}=a_1$. Write $\omega(O)$ for the boundary value, $0$ or $1$. An inside arc gives
$\operatorname{Im}\int_{\gamma_i}d\theta=\pi\big(\omega(O_{b_i})-\omega(O_{a_i})\big)$. An outside arc is the
mirror image of an inside path from $O_{b_i}$ to $O_{a_{i+1}}$, and $d\theta=\overline{\sigma^*d\theta}$ there,
so $\operatorname{Im}\int_{\gamma_i'}d\theta=-\pi\big(\omega(O_{a_{i+1}})-\omega(O_{b_i})\big)$. The sum over the
closed path is $2\pi\sum_i\big(\omega(O_{b_i})-\omega(O_{a_i})\big)$, and $\omega(O_{b_i})=1$ exactly when
$\gamma$ leaves $\Sin$ through a filled oval, $\omega(O_{a_i})=1$ exactly when it returns through one.

(c) A holomorphic differential $\eta$ all of whose periods are real vanishes, because by Riemann's
bilinear relations $\tfrac i2\int_\Sg\eta\wedge\bar\eta=\tfrac i2\sum_i(A_i\bar B_i-B_i\bar A_i)=0$ for
its periods $A_i,B_i$ on a canonical basis. The second form lists the same conditions on cycles inside
$\Sin$, on their mirror images, and on cycles through two ovals.

(d) By the maximum principle $0<\omega<1$ inside, since $\Sin$ is connected and both kinds of ovals are
present. With $w=-i\log z=p-i\ln|z|$ as coordinate on a collar, $\theta$ is holomorphic in $w$ and the
Cauchy--Riemann equations give $\partial_p\operatorname{Re}\theta=-\,|z|\,\partial_{|z|}(\pi\omega)$. By
Hopf's boundary point lemma the outward derivative of $\omega$ is strictly negative on $\Oe$ and
strictly positive on $\Of$. The bounds follow by compactness. The ovals bound $\Sin$ with one orientation,
so $\sum_j\oint\theta_j'\,dp=\int_{\partial\Sin}d\theta=0$.
\end{proof}

The Cauchy--Riemann relation in the proof of (d) is the picture in one line. The rate $\theta_j'(p)$ at
which the phase advances along band $j$ is $\pi$ times the field at the surface of that conductor, in the
coordinate $w$, that is, its charge density. The last relation in (d) says that the filled and the empty bands
carry equal and opposite charges, as the plates of a condenser do. And $h_j(p):=2\pi/\theta_j'(p)$ has the sign of
$E_j$, as the symbol of an operator with $T=\tanh(K/2)$ close to $\sgn h$ must.

The levels will be found on the Jacobian of the curve (Theorem~\ref{thm:exact}(b)), and for that the
differential is wanted in terms of the periods. In a canonical basis of cycles $a_i,b_i$ with normalised differentials $\omega_i$ and period matrix $\tau$,
statement (b) reads
\begin{equation}
d\theta=\sum_ic_i\,\omega_i,\qquad c=2\pi\big[(\operatorname{Im}\tau)^{-1}\big(k_b-\operatorname{Re}\tau\,k_a\big)+i\,k_a\big],
\label{eq:period-form}
\end{equation}
with $k_a=(k(a_i))$, $k_b=(k(b_i))$, because the $a_i$-period of $\sum c_i\omega_i$ is $c_i$ and the
$b_i$-period is $(\tau c)_i$. In a basis in which no $a_i$ crosses a filled oval, and with $e:=k_b$, this
is $d\theta=2\pi\sum_i[(\operatorname{Im}\tau)^{-1}e]_i\,\omega_i$. For chiral two-band symbols Its, Mezzadri and Mo~\cite{ItsMezzadriMo2008} have such a vector $e$
(Section~\ref{sec:exact}). The characterisation by a harmonic measure, which we have not met in the
entanglement literature, gives existence, uniqueness and the sign for any number of bands at once.

For two bands the differential can be written down up to a few real numbers.

\begin{proposition}[two bands]
\label{prop:two-band}
Let $n=2$, $y=E-\tfrac12\tr H$, so that the curve is $y^2=\Delta(z)$ with
$\Delta=\tfrac14(H_{11}-H_{22})^2+H_{12}H_{21}$ a Laurent polynomial with exponents in $[-2R,2R]$, and assume
that its two end coefficients do not vanish. Then $g=2R-1$, the holomorphic differentials are
$z^k\,dp/y$ with $|k|\le R-1$ (where $dp=dz/iz$), and
\begin{equation}
\theta_\pm'(p)=\pm\frac{\cT(p)}{\sqrt{\Delta(e^{ip})}},\qquad \cT(p)=\sum_{|k|\le R-1}c_ke^{ikp}>0,\quad c_{-k}=\bar c_k .
\label{eq:two-band}
\end{equation}
The $2R-1$ real parameters of $\cT$ are fixed by the conditions of
Proposition~\ref{prop:dtheta}(c). The matrix function with eigenvalues $h_\pm=2\pi/\theta_\pm'$ on the
eigenvectors of $H$ is
\begin{equation}
h(z)=\frac{2\pi}{\cT(z)}\Big(H(z)-\tfrac12\tr H(z)\Big).
\label{eq:two-band-h}
\end{equation}
\end{proposition}

\begin{proof}
$\Delta$ has $4R$ roots in $\bbC^*$, which are simple by (H2), and the points over $0$ and $\infty$ are
unramified, so $g=2R-1$. The listed forms are holomorphic and there are $2R-1$ of them. Reality on the
ovals gives $c_{-k}=\bar c_k$, and positivity is Proposition~\ref{prop:dtheta}(d). The linear system for the
coefficients is non-singular because a solution of the homogeneous conditions is real on the ovals with
all periods real, hence zero. The last formula holds because $H-\tfrac12\tr H$ has the eigenvalues
$\pm\sqrt\Delta$.
\end{proof}

Two consequences are immediate. Adding a multiple $f(p)$ of the identity to $H$ changes neither the filled
states nor $h$. And for range one $\cT$ is a constant, so $h$ is a constant times the traceless part of
$H$. Section~\ref{sec:example} is the case $R=2$ with a real symbol.

A second family shows the potential in a plane one can draw. Let $n=3$ and suppose that
\begin{equation}
\det(H(z)-E)=A(E)-\big(z+z^{-1}\big)\,b(E),
\label{eq:jacobi}
\end{equation}
with $A$ a cubic and $b$ of degree at most one. Chains of three sites with nearest-neighbour hopping are
of this kind with $b$ constant, and so is
\begin{equation}
H(z)=\begin{pmatrix}v_1&-t_1&-t_3z\\ -t_1&v_2&-t_2-t_4z\\ -t_3/z&-t_2-t_4/z&v_3\end{pmatrix},
\label{eq:three-band}
\end{equation}
which has one more hopping $t_4$. For each $E$ outside the bands the equation $z+z^{-1}=A(E)/b(E)$ has
exactly one root in the unit disc. So $E$ maps $\Sin$ one to one onto the Riemann sphere cut along the three
bands, and the two sides of each cut are the two halves of an oval. There, $\omega$ is the harmonic measure
of the filled bands in the complement of the spectrum: the potential of three conducting strips on the
real axis, one of them held at potential one (Figure~\ref{fig:omega}). The curve has genus two, its holomorphic
differentials are $dE/w$ and $E\,dE/w$ with $w=b(E)(z-z^{-1})$, $w^2=A^2-4b^2$, and
$dp=-i\,N(E)\,dE/(b(E)\,w)$ with $N=A'b-Ab'$. With one band filled, $\operatorname{Im}\theta$ must not change
across the gap between the two empty bands and must change by $\pi$ across the gap at the Fermi level.
Writing $e_1<\dots<e_6$ for the band edges, this gives
\begin{equation}
d\theta=ia_\theta\,\frac{(E-E_0)\,dE}{w},\qquad
E_0=\frac{\int_{e_4}^{e_5}E\,dE/|w|}{\int_{e_4}^{e_5}dE/|w|},\qquad
|a_\theta|=\pi\Big/\!\int_{e_2}^{e_3}\frac{|E-E_0|\,dE}{|w|},
\label{eq:three-band-theta}
\end{equation}
and on the ovals
\begin{equation}
\theta_j'(p)=-a_\theta\,\frac{(E-E_0)\,b(E)}{N(E)}\bigg|_{E=E_j(p)},
\label{eq:three-band-thp}
\end{equation}
with the sign of $a_\theta$ fixed by Proposition~\ref{prop:dtheta}(d). The differential has a zero at
$E_0$, inside the gap between the two empty bands. It is the point where the level lines of $\omega$ cross,
and where the field vanishes. This zero will matter in Section~\ref{sec:criterion}.

\section{An eigenvector as a section over the curve}
\label{sec:rep}

We now write an eigenvector as a function on the curve. This is the method of commutative factorisation~\cite{Zverovich1971}, whose sources
Section~\ref{sec:exact} describes. Jordan, Gangardt and
Abanov~\cite{JordanGangardtAbanov2026} have recently applied it to a two-band chain at genus one, for a
different operator, finding positions from the curve by steepest descent.

Fix $\kappa_1>0$ such that the closed annulus $e^{-\kappa_1}\le|z|\le e^{\kappa_1}$ contains no ramification
point of $z$ at all, also none between two bands of the same sign. Then $\kappa_1\le\kappa_0$, and
$\kappa_1$ may be much smaller than $\kappa_0$. The collar $A_j$ is the component of
$\pi^{-1}\{e^{-\kappa_1}\le|z|\le e^{\kappa_1}\}$ that contains $O_j$. The collars are disjoint annuli on which
$z$ is a coordinate.

For an eigenvector $Tv=\nu v$ with $\hn=(S-\nu)\hv$ as in Lemma~\ref{lem:T}(e), pair with a frame $\ell$
of $\Lam$ and put
\begin{equation}
\Gin=\ip{\ell}{\hv},\qquad\Gout=\frac{\ip{\ell}{\hn}}{1-\nu} .
\end{equation}
Under a change of frame both are multiplied by the same function, so they are sections of the dual bundle
$\Lam^*$. The first lives on the inner half of the curve and the second on the outer half. The first lemma
says how they meet on the ovals.

\begin{lemma}[no jump, two sections]
\label{lem:collar}
$\Gin$ is a holomorphic section of $\Lam^*$ over $\bSin\cup\bigcup_jA_j$, and $\Gout$ over
$\bSout\cup\bigcup_jA_j$. $\Gout$ vanishes on the divisor $\Dinf=\pi^*(\infty)$, which has degree $n$. On
the whole collar $A_j$
\begin{equation}
\Gout=c_j\,\Gin,\qquad c_j=1\ \ (O_j\subset\Oe),\qquad c_j=-e^{\eps}\ \ (O_j\subset\Of).
\label{eq:collar}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:T}(e), $\hv$ is analytic in $|z|<e^{\kappa_0}$, $\hn$ in $|z|>e^{-\kappa_0}$, and
$\hn=(S-\nu)\hv$ is an identity between analytic functions on the annulus. On $A_j$ there is no
ramification, so the identity $\ell_j(z)S(z)=\sgn(E_j)\,\ell_j(z)$ continues from the circle. Hence
$\ip{\ell_j}{\hn}=(\sgn E_j-\nu)\ip{\ell_j}{\hv}$, and $(-1-\nu)/(1-\nu)=-e^{\eps}$. At a point over $\infty$
with ramification index $e$ and local coordinate $t$, $z^{-1}=t^{e}$ and $\hn=O(z^{-1})$.
\end{proof}

Nothing jumps, then. On each collar there are two analytic sections, and they differ by a constant. As
sections of $\Lam^*$ they have no poles; poles appear only when $\ell$ is normalised against a fixed vector.
The second lemma recovers the vector from the section, and a matrix function of $H$ from a function on
the curve.

\begin{lemma}[inversion over $\bbC^*$]
\label{lem:inversion}
Let $U\subset\bbC^*$ be open and $G$ a holomorphic section of $\Lam^*$ over $\pi^{-1}(U)$. Then
\begin{equation}
\hv(z)=\sum_{P\in\pi^{-1}(z)}\frac{r(P)\,G(P)}{\ip{\ell(P)}{r(P)}}
\label{eq:inversion}
\end{equation}
is holomorphic on $U$, and it is the only vector function with $\ip{\ell(P)}{\hv(z)}=G(P)$. So
$v\mapsto\ip{\ell}{v}$ is an isomorphism from $\cO^n$ to $\pi_*\Lam^*$ over $\bbC^*$. Consequently, for $f$
meromorphic on $\Sg$, the matrix function
$f(H(z)):=\sum_{P\in\pi^{-1}(z)}f(P)\,r(P)\ell(P)/\ip{\ell(P)}{r(P)}$ is holomorphic at $z_0\in\bbC^*$ if and
only if $f$ is holomorphic at every point of the fibre over $z_0$.
\end{lemma}

\begin{proof}
Where the $n$ points of the fibre are distinct, the $\ell(P_i)$ and $r(P_i)$ are biorthogonal up to the
factors $\ip{\ell}{r}\neq0$. At a ramification point with $z-z_0=t^e$, the summand $\Phi(t)$ has a pole of
order at most $e-1$ by Lemma~\ref{lem:curve}(iv), and the sum over the local sheets is
$\sum_{i<e}\Phi(\zeta^it)$ with $\zeta=e^{2\pi i/e}$, which keeps only the powers $t^{ke}$ and is therefore
holomorphic in $z$. Uniqueness holds at generic $z$ and then by continuity.

For the last sentence, $\ip{\ell}{f(H)v}=f\,\ip{\ell}{v}$. If $f(H)$ is holomorphic at $z_0$, then for a
constant vector $v$ with $\ip{\ell(P)}{v}\neq0$ the section $f\,\ip{\ell}{v}$ is holomorphic at $P$, so $f$
is. Conversely, \eqref{eq:inversion} applied to $fG$ with $G=\ip{\ell}{v}$ gives a holomorphic vector
function equal to $f(H)v$ at generic $z$.
\end{proof}

The last clause of the lemma says when a function on the curve gives a holomorphic matrix function. Section~\ref{sec:criterion} uses it to decide whether
the leading symbol has finite range, and the third hypothesis, in Section~\ref{sec:exact}, asks for the same
property at $z=0$ and $z=\infty$.

The two sections differ by the constant $-e^{\eps}$ on a filled oval, and the exponential of
Section~\ref{sec:differential} was made to absorb the modulus of this constant. What it leaves is a factor of
modulus one on each closed path, that is, a character. Let $\chi_\eps$ be the unitary character of the
fundamental group of $\Sg$,
\begin{equation}
\chi_\eps(\gamma)=(-1)^{k(\gamma)}\exp\Big(-\frac{i\eps}{2\pi}\operatorname{Re}\oint_\gamma d\theta\Big),
\label{eq:character}
\end{equation}
with $k(\gamma)$ as in Proposition~\ref{prop:dtheta}(b), and $\cL_{\chi_\eps}$ its flat unitary line
bundle. The theorem says that after division by the exponential the two sections become one, on the whole
curve.

\begin{theorem}[representation]
\label{thm:rep}
Assume (H1) and (H2). For every eigenvector $v$ of level $\eps$,
\begin{equation}
G=e^{i\eps\theta/2\pi}\,s,\qquad s\in H^0\big(\Sg,\ \Lam^*(-\Dinf)\otimes\cL_{\chi_\eps}\big),
\label{eq:G}
\end{equation}
and $v\mapsto s$ is linear and injective on the eigenspace. The modulus $|s|$, in any local frame, is one
single-valued function on $\Sg$:
\begin{equation}
|s|=e^{\eps\omega/2}\,|\Gin|\ \text{ on }\bSin,\qquad |s|=e^{-\eps\,\omega\circ\sigma/2}\,|\Gout|\ \text{ on }\bSout .
\label{eq:modulus}
\end{equation}
On the ovals, in the orthonormal frames $r_j(p)$, $a_j=e^{i\eps\theta_j/2\pi}s_j$ with $|a_j|=|s_j|$ on $\Oe$
and $|a_j|=e^{-\eps/2}|s_j|$ on $\Of$, and the section is balanced, at each $p$ and in norm:
\begin{equation}
\sum_{O_j\subset\Oe}|s_j(p)|^2=\sum_{O_j\subset\Of}|s_j(p)|^2,\qquad
\|s\|^2=\frac{2\,\|v\|^2}{1+e^{-\eps}} .
\label{eq:balance}
\end{equation}
\end{theorem}

\begin{proof}
\emph{Moduli.} Inside, $|e^{-i\eps\theta/2\pi}|=e^{\eps\omega/2}$ is single-valued, so
$s_{\mathrm{in}}:=e^{-i\eps\theta/2\pi}\Gin$ has only the unimodular multipliers
$\exp(-i\eps\oint_\gamma d\theta/2\pi)$ on cycles of $\Sin$, where the periods of $d\theta$ are real.

Continue $\theta$ through $\Oe$: for $Q\in\Sout$ put
$\tilde\theta(Q)=\theta(P_0)+\overline{\theta(\sigma Q)-\theta(P_0)}$ with $P_0\in\Oe$. Then
$\operatorname{Im}\tilde\theta=-\pi\,\omega\circ\sigma$, single-valued, tending to $-\pi$ at $\Of$. Put
$s_{\mathrm{out}}=e^{-i\eps\tilde\theta/2\pi}\Gout$. Across an empty oval it continues $s_{\mathrm{in}}$, by
\eqref{eq:collar} with $c_j=1$.

Across a filled oval continue $\theta$ locally from inside, as $\theta_{\mathrm{loc}}$. On the outer half of
the collar $\operatorname{Im}\theta_{\mathrm{loc}}=2\pi-\pi\,\omega\circ\sigma$, so
$\theta_{\mathrm{loc}}-\tilde\theta=\varrho+2\pi i$ there with a real constant $\varrho$, and by
\eqref{eq:collar}
\begin{equation}
s_{\mathrm{loc}}:=e^{-i\eps\theta_{\mathrm{loc}}/2\pi}\,\Gin
=-e^{-\eps}\,e^{-i\eps(\varrho+2\pi i)/2\pi}\,s_{\mathrm{out}}=-e^{-i\eps\varrho/2\pi}\,s_{\mathrm{out}} .
\label{eq:cancel}
\end{equation}
The factor $e^{\eps}$ of the collar relation is cancelled exactly by the change of
$\operatorname{Im}\theta$ by $2\pi$. So $s$ is a global holomorphic section of $\Lam^*$ twisted by the
character \eqref{eq:character}, its modulus is as stated, and it vanishes on $\Dinf$ by
Lemma~\ref{lem:collar}. If $s=0$ then $\Gin=0$, hence $\hv=0$ by \eqref{eq:inversion}.

\emph{Norms.} In the orthonormal frames $\sum_j|a_j(p)|^2=|\hv(e^{ip})|^2$, and
$\ip{v}{Sv}=\ip{v}{Tv}=\nu\|v\|^2$ gives $\ip{v}{P_\mp v}=(1+e^{\pm\eps})^{-1}\|v\|^2$. With
$\|s_j\|=e^{\eps/2}\|a_j\|$ on $\Of$ this is the norm identity.

\emph{Balance at each $p$.} The $k$-th Fourier coefficient of the function
$\hv^\dagger(S-\nu)\hv=\hv^\dagger\hn$ on the circle is $\sum_xv_x^\dagger n_{x+k}$, which vanishes for
$k\ge0$ because $v$ lives on $x\ge0$ and $n$ on $x<0$. The function is real, so all its coefficients vanish.
Hence $(1-\nu)\sum_{\Oe}|a_j(p)|^2=(1+\nu)\sum_{\Of}|a_j(p)|^2$ for every $p$, and
$(1+\nu)/(1-\nu)=e^{\eps}$.
\end{proof}

The balance \eqref{eq:balance} says that at each momentum the section has equal weight on the filled and on
the empty bands, and the eigenvector itself has less on the filled ones by the factor $e^{-\eps}$.
The function $s_j(p)$ is not periodic: going once round the oval multiplies it by a number of modulus
one. Only $|s_j|$ and local derivatives are used below. The section depends on the level only through the
point $\chi_\eps$ of the compact torus of unitary characters. As $\eps$ varies this point moves along a
one-parameter subgroup of the torus, whose frequencies are the real periods of $d\theta$: a cycle $\gamma$
contributes the period $(2\pi)^2/|\operatorname{Re}\oint_\gamma d\theta|$ in $\eps$.

\section{The bound that does not see the level}
\label{sec:loc}

Everything in \eqref{eq:G} that depends on the level has been put into the exponential and into a unitary
character. The section $s$ that remains is holomorphic, and its modulus is an ordinary function on the
compact curve. A holomorphic function on a bordered surface is bounded inside by its boundary values, and
this bound uses the modulus only. That is the whole reason why the constants below do not depend on $\eps$.

Fix $\kappa_1$ as in Section~\ref{sec:rep}. Fix nowhere-vanishing holomorphic frames $e_{\mathrm{in}}$ and
$e_{\mathrm{out}}$ of $\Lam^*$ on neighbourhoods of $\bSin\cup\bigcup_jA_j$ and of
$\bSout\cup\bigcup_jA_j$. They exist because holomorphic line bundles on non-compact Riemann surfaces are
trivial~\cite{Forster1981}. For each band fix a real-analytic unit eigenvector $r_j(p)$ whose adjoint
continues holomorphically and boundedly to a strip $|\operatorname{Im}p|<\kappa_1'$, $\kappa_1'\le\kappa_1$. On
the collar $A_j$ let $s$ mean the local continuation
$s_{\mathrm{loc}}=e^{-i\eps\theta_{\mathrm{loc}}/2\pi}\Gin$ across $O_j$, which on the outer half is a
constant of modulus one times $s_{\mathrm{out}}$, by \eqref{eq:cancel}.

\begin{proposition}[uniform bound]
\label{prop:uniform}
Assume (H1) and (H2). For every eigenvector of $K$, with $\|s\|$ as in \eqref{eq:bound},
\begin{equation}
\sup_{\bigcup_jA_j}\big|s/e_{\mathrm{in}}\big|\le C_1\,\|s\|,\qquad
\sup_p\big|s_j^{(k)}(p)\big|\le C_1'\,k!\,\kappa_1'^{-k}\,\|s\| .
\label{eq:uniform}
\end{equation}
$C_1$ and $C_1'$ depend on $H$ and on the frames only.
\end{proposition}

\begin{proof}
Put $f_{\mathrm{in}}=s/e_{\mathrm{in}}$ on $\bSin\cup\bigcup_jA_j$. It is holomorphic and multivalued with
multipliers of modulus one, so $|f_{\mathrm{in}}|$ is single-valued, continuous up to and across the ovals
by Lemma~\ref{lem:collar}, and subharmonic. Let $k_1$ bound $|e_{\mathrm{in}}|^{\pm1}$ and
$|e_{\mathrm{out}}|^{\pm1}$ on ovals and collars, measured in the unit frames, and $k_3$ bound
$|e_{\mathrm{out}}/e_{\mathrm{in}}|^{\pm1}$ on the collars.

On $\bSin$ a subharmonic function lies below the harmonic function with the same boundary values. For $P$
on $\Gamma_{\mathrm{in}}$, the union of the inner edges $|z|=e^{-\kappa_1}$ of the collars,
\begin{equation}
|f_{\mathrm{in}}(P)|\le\int_{\partial\Sin}|f_{\mathrm{in}}|\,d\omega_P\le k_2\sum_j\int|f_{\mathrm{in}}|\,dp ,
\end{equation}
where $\omega_P$ is the harmonic measure seen from $P$ and $k_2$ is the supremum of its density with
respect to $dp$ over the compact set $\Gamma_{\mathrm{in}}$, finite by Harnack's inequality. The fibre over
$z=0$ lies inside and needs no attention. The same holds on $\bSout$ with $e_{\mathrm{out}}$ and
$s_{\mathrm{out}}$, since $\Gout$ is holomorphic there including the fibre over $\infty$. This gives a
constant $k_2'$ on the outer edges $\Gamma_{\mathrm{out}}$. The boundary function is the same one, because
$|s_{\mathrm{out}}|=|s_{\mathrm{in}}|$ on every oval by \eqref{eq:modulus}.

On the closed annulus $A_j$ the function $|s_{\mathrm{loc}}/e_{\mathrm{in}}|$ is subharmonic, so its
maximum is attained on $\partial A_j\subset\Gamma_{\mathrm{in}}\cup\Gamma_{\mathrm{out}}$, where it has just
been bounded (on $\Gamma_{\mathrm{out}}$ after multiplication by $|e_{\mathrm{out}}/e_{\mathrm{in}}|$).
Finally $\sum_j\int|s_j|\,dp\le2\pi\sqrt n\,\|s\|$ by the Cauchy--Schwarz inequality. Together,
with $|f_{\mathrm{in}}|\le k_1|s_j|$ on the ovals, $C_1=k_1k_3\max(k_2,k_2')\,2\pi\sqrt n$. The bound for the
derivatives is Cauchy's estimate on discs of radius $\kappa_1'$ in the $p$-plane, applied to
$s_{\mathrm{loc}}$ in the continued frame $r_j$, in which $e_{\mathrm{in}}$ is bounded on the strip.
\end{proof}

This is the standard pointwise estimate for Hardy classes of character-automorphic functions on a bordered
surface, in the setting of Widom, Hasumi, and Sodin and
Yuditskii~\cite{Widom1971,Hasumi1983,SodinYuditskii1997}. It is uniform in the character because the
modulus is single-valued and subharmonic. We have written the proof out because it is short and because the
constants are needed. The estimate controls $s'$ and never $s'/s$, so zeros of $s$ near an oval do no harm.
The factor on
the right of \eqref{eq:uniform} is $\|s\|$ and not its bound $\sqrt2\,\|v\|$, and for $\eps<0$ the
difference matters in the next proof.

To read positions from \eqref{eq:rep} we need the position operator in the band basis. Let
$x_D=\sum_jP_jxP_j$ and $B_x=x-x_D$. From
\begin{equation}
-i\partial_p(r_ja_j)=r_j\,(-i\partial_p+\mathcal A_j)\,a_j+\sum_{i\neq j}r_i\,\beta_{ij}\,a_j,\qquad
\mathcal A_j=-i\,r_j^\dagger r_j',\quad\beta_{ij}=-i\,r_i^\dagger r_j'=\frac{-i\,r_i^\dagger H'r_j}{E_j-E_i},
\end{equation}
$x_D$ acts on the amplitude of band $j$ as $L:=-i\partial_p+\mathcal A_j$, and $B_x$ is multiplication by the
bounded Hermitian matrix $\beta$, with
$\|B_x\|\le\sqrt n\,\sup_p\|H'\|/\min_{i\neq j,\,p}|E_i-E_j|$ (bound the norm of $\beta$ by its
Hilbert--Schmidt norm, and that of $H'$ in the eigenbasis by $\sqrt n\,\|H'\|$).

The operator $L$ applied to $e^{i\eps\theta_j/2\pi}s_j$ brings down $\eps\theta_j'/2\pi$ from the
exponential, and what is left is a derivative of $s_j$, which is bounded. So the position of an eigenvector
differs from $\eps\Theta$, with $\Theta$ the operator of Theorem~\ref{thm:main}, by a bounded amount. The theorem says this for the eigenvector itself, for
functions of its position, and for the levels that make up a packet.

\begin{theorem}[where an eigenvector sits]
\label{thm:loc}
Assume (H1) and (H2). There are constants depending only on $H$ such that for every eigenvector $v_k$ of
$K$ with level $\eps_k$, normalised and extended by zero to $\bbZ$:
\begin{enumerate}
\item[(a)] $\|(x-\eps_k\Theta)v_k\|\le C_0=\sqrt{2n}\,C_1''+\|B_x\|$, and
$\|(x_D-\eps_k\Theta)^mv_k\|\le C_m$ for all $m\ge1$.
\item[(b)] For $g\in C_c^\infty(\mathbb R)$, $\|(g(x/\eps_k)-g(\Theta))v_k\|\le C_g/|\eps_k|$. In particular,
for $\psi\in C^\infty(S^1)$,
\begin{equation}
\big\langle v_k,\ \psi(p)P_j\,g(x/\eps_k)\,v_k\big\rangle
=\int\!\frac{dp}{2\pi}\,\psi(p)\,g\Big(\frac{\theta_j'(p)}{2\pi}\Big)\,|a_j(p)|^2+O(1/|\eps_k|) .
\label{eq:loc-b}
\end{equation}
\item[(c)] Let $\hat\phi_0=r_j(p)\chi(p)$ with $\chi$ smooth and supported in a closed arc $I$,
$\|\phi_0\|=1$, let $\phi_{x_0}=\Pi\tau_{x_0}\phi_0$ be its translate by $x_0$ cut to the half-line, and
$m_{x_0}$ the spectral measure of $K/x_0$ in $\phi_{x_0}$. Then for every $\eta>0$ and $N\ge0$
\begin{equation}
\int_{\dist(u,\,h_j(I))>\eta}(1+|u|^N)\,dm_{x_0}(u)\xrightarrow[x_0\to\infty]{}0,\qquad h_j=\frac{2\pi}{\theta_j'} .
\label{eq:loc-c}
\end{equation}
Hence, for continuous $f$ of polynomial growth and $p_0\in I$,
$\limsup_{x_0\to\infty}|\ip{\phi_{x_0}}{f(K/x_0)\phi_{x_0}}-f(h_j(p_0))|\le\operatorname{osc}_{h_j(I)}f$, and
letting $I$ shrink to $p_0$ afterwards, $\langle K\rangle/x_0\to2\pi/\theta_j'(p_0)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $L(e^{i\eps\theta_j/2\pi}s_j)=e^{i\eps\theta_j/2\pi}(\eps\theta_j'/2\pi+L)s_j$, the vector
$(x_D-\eps\Theta)^mv$ has the band amplitudes $e^{i\eps\theta_j/2\pi}L^ms_j$, and by the moduli in
Theorem~\ref{thm:rep}
\begin{equation}
\|(x_D-\eps\Theta)^mv\|^2=\sum_{O_j\subset\Oe}\|L^ms_j\|^2+e^{-\eps}\sum_{O_j\subset\Of}\|L^ms_j\|^2 .
\end{equation}
By Proposition~\ref{prop:uniform} and the bounds on the derivatives of $\mathcal A_j$, each
$\|L^ms_j\|\le C_m''\|s\|$, so the right side is at most
$n(C_m'')^2\|s\|^2(1+e^{-\eps})=2n(C_m'')^2$ for both signs of $\eps$, by \eqref{eq:balance}. Then
$x-\eps\Theta=(x_D-\eps\Theta)+B_x$. The vector $v_k$ lies in the domain of $x^m$ because it decays
exponentially, by Lemma~\ref{lem:T}(e).

(b) Put $X=x/\eps$. For $\operatorname{Im}\zeta\neq0$,
$(X-\zeta)^{-1}-(\Theta-\zeta)^{-1}=(X-\zeta)^{-1}(\Theta-X)(\Theta-\zeta)^{-1}$ and
$(\Theta-X)(\Theta-\zeta)^{-1}=(\Theta-\zeta)^{-1}(\Theta-X)-\eps^{-1}[x,(\Theta-\zeta)^{-1}]$, where
$[x,(\Theta-\zeta)^{-1}]=-(\Theta-\zeta)^{-1}[x,\Theta](\Theta-\zeta)^{-1}$ and $[x,\Theta]$ is the bounded
multiplier $-i\,d\Theta/dp$. Since $\Theta(p)$ is Hermitian, $\|(\Theta-\zeta)^{-1}\|\le|\operatorname{Im}\zeta|^{-1}$.
Applied to $v$, with (a), the norm of the difference of resolvents is at most
$|\eps|^{-1}(C_0|\operatorname{Im}\zeta|^{-2}+\|\Theta'\||\operatorname{Im}\zeta|^{-3})$. The
Helffer--Sj\"ostrand formula~\cite{DimassiSjostrand1999} with an almost-analytic extension $\tilde g$,
$|\bar\partial\tilde g|\le C|\operatorname{Im}\zeta|^3$, gives the claim. Formula \eqref{eq:loc-b} follows
because $\psi P_j$ and $g(\Theta)$ are commuting multipliers.

(c) The proof is a non-stationary phase argument built on (a), with the count of levels from
Lemma~\ref{lem:T}(d) to sum over the levels far from the packet. It is given in Appendix~\ref{app:packets}.
\end{proof}

In (c) the order of limits is $x_0\to\infty$ at fixed window $I$, and then
$I\to\{p_0\}$. A joint limit with a packet that widens more slowly than $x_0$ would need the dependence of
the constants on the derivatives of $\chi$, which is polynomial and which we have not followed. Gaussian
packets are covered after their momentum tails are cut.

We have not computed the constants, so the proof gives no scale beyond which ``large $\eps$'' begins. They
grow when a gap closes, since the strip of analyticity of the frames narrows. One can follow the chain of
constants as a ramification point approaches the circle, $\kappa_1\to0$. The density of
harmonic measure on the collar edge grows like $1/\kappa_1$, or like $\kappa_1^{-1/2}$ if the last step is
done against the Poisson kernel, so that the route of the proof gives
$\sup|s_j^{(k)}|\lesssim\kappa_1^{-1/2-k}\|s\|$. This is argued and not proved.

\begin{remark}[reducible curves]
\label{rem:reducible}
(H2) excludes a chain that splits into independent species, $H=H^{(1)}\oplus H^{(2)}$. For such a chain $K$
is the direct sum of the entanglement Hamiltonians of the species, and the results apply to each species
that satisfies (H1) and (H2) by itself. A species all of whose bands are filled, or all empty, contributes
the eigenvalue $-1$, or $+1$, of $T$, that is, infinite levels only. A reducible curve whose components are
not decoupled in this way is not treated here. What fails on the approach to a reducible curve is
uniformity (Section~\ref{sec:observations}).
\end{remark}

\section{When the weighted Hamiltonian is right}
\label{sec:criterion}

By Theorem~\ref{thm:loc}(c), a wide packet of band $j$ and momentum $p$ at depth $x$ sees $K$ as the number
$x\,h_j(p)$ with $h_j=2\pi/\theta_j'$. The function $h=2\pi\,dp/d\theta$ is meromorphic on $\Sg$, and it
defines a matrix function
\begin{equation}
h(z)=\sum_{P\in\pi^{-1}(z)}h(P)\,\frac{r(P)\,\ell(P)}{\ip{\ell(P)}{r(P)}} ,
\label{eq:leading}
\end{equation}
which on the circle is $\sum_jh_j(p)P_j(p)$. We call $x\,h(z)$ the leading symbol. The statements of this
section are about this function.

The weighted Hamiltonian has the leading symbol $x$ times a multiple of $H$. So the question is when
$h_j(p)$ is a multiple of $E_j(p)$.

\begin{corollary}[the criterion]
\label{cor:bw}
Assume (H1) and (H2). Then $h_j(p)=c'E_j(p)$ for all bands and momenta, with one constant $c'$, if and only
if
\begin{equation}
d\theta=c\,\frac{dp}{E}\quad\text{on }\Sg,\qquad c=2\pi/c'>0 .
\label{eq:criterion}
\end{equation}
\end{corollary}

\begin{proof}
Equality on the ovals is $\theta_j'=2\pi/(c'E_j)$, and two meromorphic differentials on the irreducible
curve $\Sg$ that agree on an oval agree everywhere. The sign of $c$ is Proposition~\ref{prop:dtheta}(d).
\end{proof}

Then, and only then, the inverse temperature $\beta_j(p;x)=x\,h_j(p)/E_j(p)$ is the same for all bands and
momenta, namely $c'x$, and the leading symbol is that of the weighted Hamiltonian.

The criterion \eqref{eq:criterion} measures $E$ from zero, whereas $K$ does not know where in the gap the
zero of energy is, since it depends on $H$ only through the projection on the filled states. If the
criterion fails one should therefore ask whether it holds for $H-E_{\mathrm F}$ with another
$E_{\mathrm F}$ in the gap. It can hold for at most one, since
$c/(E-E_{\mathrm F})=c'/(E-E_{\mathrm F}')$ on the curve would make $E$ constant. And since $d\theta$
is holomorphic, \eqref{eq:criterion} requires in particular that $dp/E$ be holomorphic, which fails when $E$
vanishes somewhere on the curve away from a ramification point of $z$.

For two bands Proposition~\ref{prop:two-band} makes the criterion explicit: $\cT$ constant and $\tr H=0$
(or $\tr H=2E_{\mathrm F}$, for $H-E_{\mathrm F}$). Without the second condition $h$ is still a multiple of the
traceless part of $H$, whose filled states are the same. At genus one $\cT$ is constant of necessity. So the
chains of Eisler's theorem meet the criterion. That $K$ itself is the weighted operator for them is his
theorem.

The criterion is not confined to curves with a single holomorphic differential. Let $H_1$ satisfy (H1),
(H2) and put $H_N(z)=H_1(z^N)$. The chain of $H_N$ is $N$ interleaved copies of the chain of $H_1$, so its
entanglement Hamiltonian is the direct sum of $N$ copies of that of $H_1$: at the cell $x=Nx'+\varrho$ it is
$K_1$ at $x'$. The curve $\Sg_N$ is the pull-back of $\Sg_1$ under $z\mapsto z^N$. It is smooth over $\bbC^*$
and connected, since an oval of $\Sg_1$ has winding number one in $z$. The harmonic measure pulls back, so
$\theta_{N,j}'(p)=N\,\theta_{1,j}'(Np)$ and the leading symbol is $(x/N)\,h_1(z^N)$, as it must be. If
$d\theta_1=c\,dp/E$ then $d\theta_N=Nc\,dp/E$. For the nearest-neighbour chain \eqref{eq:g1-chain} below,
$\Sg_N$ has genus $N$ for odd $N$ and $N-1$ for even $N$, so the criterion holds on curves of every odd genus, and a curve of two bands has no other.

In the other direction, a curve of higher genus has several holomorphic differentials and $d\theta$ need
not be $dp/E$. Apart from the interleaved chains, the criterion fails in every chain of higher genus that we
have computed.
Section~\ref{sec:example} gave two bands of range two. Two further chains have nearest-neighbour couplings
only, and more bands:
\begin{equation}
H(z)=\begin{pmatrix}0&Q(z)\\ Q(1/z)^{T}&0\end{pmatrix},\qquad Q(z)=M-Vz,
\label{eq:species}
\end{equation}
with
\begin{equation}
M=\begin{pmatrix}3&0.6\\0.6&3.6\end{pmatrix},\ V=\begin{pmatrix}1&0\\0&2\end{pmatrix}
\qquad\text{and}\qquad
M=\begin{pmatrix}3&0.9&0.3\\0.5&3.3&1.1\\-0.4&0.8&3.9\end{pmatrix},\ V=\begin{pmatrix}1&0&0\\0&1.3&0\\0&0&1.6\end{pmatrix} .
\label{eq:species-M}
\end{equation}
These are two, respectively three, dimerised chains with different hoppings, coupled inside the cell. The
bands are $\pm E_b(p)$ with $E_b^2$ the eigenvalues of $Q(z)Q(1/z)^T$. We computed the differential from
the conditions of Proposition~\ref{prop:dtheta}(c) in a basis of holomorphic differentials
(Appendix~\ref{app:values}). Over bands and momenta the slope $2\pi/\theta'$ runs from $3.24$ to $13.23$ for
two species and from $3.20$ to $13.63$ for three. Its ratio to the slope of the weighted Hamiltonian with
the density-matched prefactor lies between $0.80$ and $1.24$ for two species ($17.7$ per cent in the root
mean square) and between $0.72$ and $1.26$ for three ($21.0$ per cent). So the temperature differs from band
to band at one momentum, and along each band. On blocks of 84 and 76 cells the packet slopes agree with
the law, evaluated in the same packets, to $0.4$ and $0.3$ per cent in the root mean square ($0.8$ per cent
at worst) and miss the weighted Hamiltonian by $16$ and $20$ per cent (Tables~\ref{tab:sp2}
and~\ref{tab:sp3}). The fits run through between 4 and 26 packet centres and support no further digit. From
the point values $2\pi/\theta'(p_0)$ the lattice slopes differ by up to $2.6$ per cent.

A weaker property than \eqref{eq:criterion} is that the leading symbol have finite range. It turns on the
zeros of $d\theta$: the function $h=2\pi\,dp/d\theta$ has a pole wherever $d\theta$ vanishes to higher order
than $dp$.

\begin{proposition}[locality of the leading symbol]
\label{prop:local}
Assume (H1) and (H2). The matrix function $h(z)$ is a Laurent polynomial if and only if
$\ord_Pd\theta\le e_P-1$ at every point $P$ of $\Sg^\circ$, where $e_P$ is the ramification index of $z$.
In particular it is one if $d\theta$ has no zero over $\bbC^*$, and it is not if $d\theta$ has a zero at an
unramified point. Otherwise the Fourier coefficients $h_r$ decay like $|z_*|^{|r|}$ up to powers of $r$,
where $z_*$ is the pole of $h(z)$ inside the unit disc nearest to the circle.
\end{proposition}

\begin{proof}
$h=2\pi\,dp/d\theta$ is holomorphic at $P\in\Sg^\circ$ if and only if the zero of $dp$ there, of order
$e_P-1$, covers that of $d\theta$. By the last statement of Lemma~\ref{lem:inversion}, $h(z)$ is
holomorphic at $z_0\in\bbC^*$ if and only if $h$ is holomorphic on the whole fibre. A single-valued function
holomorphic on $\bbC^*$ and meromorphic at $0$ and $\infty$ is a Laurent polynomial. The rate of decay is
that of the Laurent coefficients of a function meromorphic in an annulus, and the poles come in pairs
$z_*$, $1/\bar z_*$.
\end{proof}

For two bands the clause about ramified points is never tested: $d\theta=\cT\,dp/y$, at a branch point
$dp/y$ does not vanish, and a zero of $\cT$ there has order two in the local coordinate. So for two bands
$h$ is local exactly when $d\theta$ has no zero over $\bbC^*$, as \eqref{eq:two-band-h} shows directly, and
then $\cT$, a Laurent polynomial without zeros in $\bbC^*$ and real on the circle, is a constant. In the
example of Section~\ref{sec:example}, $\cT$ vanishes at $z+z^{-1}=10.25$, that is at $z=0.0985$, and the
coefficients of $h$ decay by this factor per cell.

With three bands the clause can bite, and it separates locality from the criterion. Take the chain
\eqref{eq:three-band} with one band filled. By \eqref{eq:three-band-thp},
\begin{equation}
h=-\frac{2\pi}{a_\theta}\,\frac{N(E)}{(E-E_0)\,b(E)}
\end{equation}
is a function of $E$ alone. Its pole at the root of $b$ lies over $z=0$ and $\infty$. Its pole at $E_0$ lies
over $\bbC^*$ at an unramified point, unless $N(E_0)=0$. In that case $E_0$ is a ramification point of $z$
and the simple zero of $d\theta$ is covered. With
\begin{equation}
\begin{aligned}
(v_1,v_2,v_3)&=(0.62378411,\ 1.25952561,\ -0.70201956),\\
(t_1,t_2,t_3)&=(0.45846445,\ 1.14445011,\ 0.45789493),
\end{aligned}
\label{eq:local-chain}
\end{equation}
the condition $N(E_0)=0$ is met at $t_4=-0.7555779$, where $E_0=0.97568$ lies over $|z|=0.4573$. Then
$N(E)/(E-E_0)$ is a quadratic polynomial $g$, and
$h(z)=-(2\pi/a_\theta)\,g(H(z))\,b(H(z))^{-1}$ is a Laurent polynomial, because $\det b(H(z))$ is a
constant multiple of $\det(H(z)-e_*)=A(e_*)$ at the root $e_*$ of $b$. Computed from \eqref{eq:leading}, its
coefficients have the Frobenius norms $25.74$ for $r=0$ and $7.46$ for $r=\pm1$, and are below
$10^{-12}$ for $|r|\ge2$. The leading symbol has range one, like $H$ itself. It is not the weighted
Hamiltonian: the best approximation of $h(z)$ by $c'(H(z)-E_{\mathrm F})$ over all $c'$ and $E_{\mathrm F}$
leaves $63$ per cent of its norm. With $t_4$ moved by $0.05$ the zero of $d\theta$ leaves the ramification
point, $h(z)$ acquires a pole at $|z|=0.4538$, and its coefficients decay by the factor $0.4538$ per cell,
with $\|h_2\|=0.008$. Here, then, $d\theta$ has zeros over $\bbC^*$ and the leading symbol is local, and it
is local without being of Bisognano--Wichmann form.

\section{The levels, when the ends are regular}
\label{sec:exact}

Theorem~\ref{thm:rep} sends an eigenvector to a holomorphic section of a line bundle. One would like the
converse, that every such section is an eigenvector, for then the levels are the values of $\eps$ at which
the bundle has a section. Over $\bbC^*$ the construction can be run backwards, by
Lemma~\ref{lem:inversion}. What can go wrong sits over $z=0$ and $z=\infty$, and a third hypothesis
excludes it.
\begin{itemize}
\item[(H3)] \emph{Regular ends.} The evaluation map $\cO^n\to\pi_*\Lam^*$, $v\mapsto\ip{\ell}{v}$, is an
isomorphism also at $z=0$ and at $z=\infty$.
\end{itemize}
The colengths $\delta_0$ and $\delta_\infty$ are the dimensions of the cokernel of the evaluation map at
the two ends, so (H3) says $\delta_0=\delta_\infty=0$. There is a test: (H3) holds at $z=0$ if and only if
$f(H(z))$ extends holomorphically to $z=0$ for every function $f$ holomorphic on $\Sg$ near the fibre over
$0$. Indeed, if the evaluation map is an isomorphism there, $f(H)v$ is the preimage of $f\,\ip{\ell}{v}$.
Conversely, if $f(H)$ is always holomorphic, the image of the evaluation map is a module over the ring of
functions holomorphic near the fibre, of finite colength, hence an ideal of that semi-local ring. It is
contained in no maximal ideal, because $\ell(P)\neq0$ and some constant vector has $\ip{\ell(P)}{v}\neq0$.
So it is the whole ring.

The correspondence between matrix polynomials and line bundles on their spectral curves is the subject of
Beauville, Narasimhan and Ramanan~\cite{BeauvilleNarasimhanRamanan1989} and of
Beauville~\cite{Beauville1990}. Hypothesis (H3) places the chain, a Laurent polynomial with two ends, in
that setting. The hypothesis is standard there, and if anything about it is new, it is its use for a chain.
The colengths enter through the
degree of the bundle.

\begin{lemma}[degree]
\label{lem:degree}
Under (H2),
\begin{equation}
\deg\Lam^*=g+n-1+\delta_0+\delta_\infty,\qquad\deg\Lam^*(-\Dinf)=g-1+\delta_0+\delta_\infty .
\end{equation}
\end{lemma}

\begin{proof}
The evaluation map is an injective map of locally free sheaves of rank $n$ on $\bbP^1$, an isomorphism over
$\bbC^*$ by Lemma~\ref{lem:inversion}, with cokernel of length $\delta_0+\delta_\infty$. So the Euler
characteristic of $\pi_*\Lam^*$ is $n+\delta_0+\delta_\infty$. It equals that of $\Lam^*$ on $\Sg$, since
$\pi$ is finite, which is $\deg\Lam^*+1-g$ by the Riemann--Roch theorem.
\end{proof}

So regular ends are exactly the case in which the bundle of Theorem~\ref{thm:rep} has the degree
$g-1$, and each unit of colength at an end raises the degree by one.

(H3) holds when $h_R$ is invertible with simple spectrum. The fibre over $0$ then consists of $n$
unramified points, the lines $\Lam_P$ tend to the $n$ independent left eigenvectors of $h_{-R}$, and the
evaluation map is an isomorphism on the fibre; likewise at $\infty$. It also holds for the
nearest-neighbour chain \eqref{eq:g1-chain} below, by the computation that follows with $R=1$. It fails for
\begin{equation}
H=\begin{pmatrix}a&q(z)\\ \tilde q(z)&-a\end{pmatrix},\qquad q\ \text{a polynomial of degree }R\ge2,\ q(0)\neq0,\quad
\tilde q(z)=\overline{q(1/\bar z)},
\label{eq:onesided}
\end{equation}
with $a$ real, where $\delta_0=\delta_\infty=\lfloor R/2\rfloor$. The reason is this. The row
$\ell=(\tilde q,\,E-a)$ is a left null row, $\tilde q=z^{-R}\times$unit near $z=0$, and
$\epsilon:=E/\tilde q$ satisfies $\epsilon^2=q/\tilde q+a^2/\tilde q^2=z^R\times$unit. A holomorphic frame of
$\Lam$ near the fibre over $0$ is $(1,\ \epsilon-a/\tilde q)$, and the evaluation map is
$v\mapsto v_1+(\epsilon-a/\tilde q)v_2$ with $a/\tilde q\in z^R\cO$. For even $R$ the fibre has two points,
$\epsilon_\pm=\pm z^{R/2}\times$unit, and the image is the set of pairs $(G_+,G_-)$ with
$G_+-G_-\in z^{R/2}\cO$, of colength $R/2$. For odd $R$ it has one point with coordinate $t=z^{1/2}$, and the
image consists of the $G_{\mathrm e}(t^2)+t\,G_{\mathrm o}(t^2)$ with $G_{\mathrm o}\in z^{(R-1)/2}\cO$, of
colength $(R-1)/2$. The computation at $\infty$ is the same.

As a check, $\ell$ vanishes at the $R$ points where $\tilde q=0$ and $E=a$, and has total order $-2R$ over
$0$ and $-R$ over $\infty$, so $\deg\Lam^*=2R$, while $g=R-1$ for even $R$ and $g=R$ for odd $R$. The excess
over $g+1$ is $2\lfloor R/2\rfloor$, as Lemma~\ref{lem:degree} requires. For the chiral chains
\eqref{eq:species} with more than one species we have not established (H3).

Under (H3) the bundle of Theorem~\ref{thm:rep} has degree $g-1$, and a bundle of that degree has a section
only on the theta divisor. As the level varies the bundle moves with the character $\chi_\eps$, which
depends on $\eps$ linearly in the exponent. So one expects the levels to be the points where a straight
line in the Jacobian meets the theta divisor.

\begin{theorem}[exact levels]
\label{thm:exact}
Assume (H1), (H2), and put $\mathcal M_\eps=\Lam^*(-\Dinf)\otimes\cL_{\chi_\eps}$.
\begin{enumerate}
\item[(a)] Under (H3) the map $v\mapsto s$ of Theorem~\ref{thm:rep} is a bijection from the eigenspace of
level $\eps$ onto $H^0(\Sg,\mathcal M_\eps)$, and $\deg \mathcal M_\eps=g-1$. So a real number $\eps$ is a level if and only
if $\mathcal M_\eps$ lies on the theta divisor, the multiplicity of the level is $\dim H^0(\Sg,\mathcal M_\eps)$, and $s$ has
exactly $g-1$ zeros beyond $\Dinf$.
\item[(b)] Take a canonical basis in which no $a$-cycle crosses a filled oval, $e=k_b$ as in
\eqref{eq:period-form}, and the Abel map $\mathcal A$ of the normalised differentials $\omega_i$, with values
in $\bbC^g/(\bbZ^g+\tau\bbZ^g)$, so that a bundle of degree zero is $\cO(D)$ with a point $\mathcal A(D)$. Then
\begin{equation}
\mathcal A\big(\cL_{\chi_\eps}\big)=\Big(\frac12+\frac{i\eps}{2\pi}\Big)\,e ,
\label{eq:line}
\end{equation}
so that the bundles $\mathcal M_\eps=\Lam^*(-\Dinf)\otimes\cL_{\chi_\eps}$ lie on a straight line with the
direction $ie/2\pi$ and the parameter $\eps$. Under (H3) the levels are the real $\eps$ at which this line
meets the image $W_{g-1}$ of the effective divisors of degree $g-1$. With a base point, and with $\mathcal K$
the vector for which $W_{g-1}$ is the zero set of $\vartheta(\,\cdot\,-\mathcal K\,|\,\tau)$ (Riemann's
theorem), they are the real zeros of
$\eps\mapsto\vartheta\big(Z_*+(\tfrac12+\tfrac{i\eps}{2\pi})e\,\big|\,\tau\big)$ with
$Z_*=\mathcal A(\Lam^*(-\Dinf))-\mathcal K$.
\item[(c)] Without (H3), Theorem~\ref{thm:rep} holds unchanged with
$\deg\Lam^*(-\Dinf)=g-1+\delta_0+\delta_\infty$. The image of the eigenspace is the set of sections $s$ for
which $e^{i\eps\theta/2\pi}s$ lies in the image of the evaluation map at both ends. These conditions depend
on $\eps$ through jets of $e^{i\eps\theta/2\pi}$ and are not unitary.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $0\neq s\in H^0(\Sg,\mathcal M_\eps)$. Define $\Gin=e^{i\eps\theta/2\pi}s$ on $\bSin$ and
$\Gout=e^{i\eps\tilde\theta/2\pi}s$ on $\bSout$. They are single-valued on each half, since on cycles of
$\Sin$ the section has the multiplier $e^{-i\eps\oint d\theta/2\pi}$ and the exponential the inverse one,
and they satisfy the collar relations \eqref{eq:collar} by the computation \eqref{eq:cancel} read
backwards. Define $\hv$ from $\Gin$ and $\hn$ from $(1-\nu)\Gout$ by \eqref{eq:inversion}. They are
holomorphic in the punctured disc and the punctured exterior by Lemma~\ref{lem:inversion}, and $\hv$ is
holomorphic at $z=0$ by (H3).

At a point of $\pi^{-1}(\infty)$ of ramification index $e_P$ the section vanishes to order $e_P$ and $z$
has a pole of that order, so $z\Gout$ is a holomorphic section near the fibre, equal to $\ip{\ell}{n'}$
with $n'$ holomorphic at $\infty$ by (H3), and $\hn=(1-\nu)n'/z$ vanishes at $\infty$. On the circle
$\ip{\ell_j}{\hn}=(\sgn E_j-\nu)\ip{\ell_j}{\hv}$ for every $j$, and the $\ell_j$ span, so
$\hn=(S-\nu)\hv$. Since $\hv$ has non-negative powers only and $\hn$ negative powers only,
$\Pi S\Pi v=\nu v$, with $\nu=\tanh(\eps/2)$, for the vector $v$ of Taylor coefficients. The degree is
Lemma~\ref{lem:degree}. A bundle of degree $g-1$ has a section if and only if it lies on the theta divisor
(Riemann's vanishing theorem~\cite{FarkasKra1992}).

(b) A section of $\cL_\chi$ is a multivalued function with the multipliers of $\chi$. Let the multipliers be
$e^{2\pi i\alpha_i}$ on $a_i$ and $e^{2\pi i\beta_i}$ on $b_i$, with $\alpha,\beta$ real, and let $f$ be such a
function, meromorphic with divisor $D$, so that $\cL_\chi=\cO(D)$. With a theta function $\vartheta_*$ of odd
non-singular characteristic and $D=\sum_in_iP_i$,
$f_0=\exp\big(2\pi i\sum_j\alpha_j\!\int^P\!\omega_j\big)\prod_i\vartheta_*\big(\int_{P_i}^P\omega\big)^{n_i}$
has the divisor $D$, the multiplier $e^{2\pi i\alpha_j}$ on $a_j$ and, since $\sum_in_i=0$, the multiplier
$\exp\big(2\pi i[(\tau\alpha)_j+\mathcal A(D)_j]\big)$ on $b_j$~\cite{FarkasKra1992}. The quotient $f/f_0$ has
no zeros or poles and trivial multipliers round the $a_j$, so it is a constant times $\exp(2\pi i\sum_jn_j\!\int^P\!\omega_j)$
with integers $n_j$, and its multipliers on the $b_j$ give $\mathcal A(D)\equiv\beta-\tau\alpha$ modulo the
period lattice. At genus one this is the computation in the proof of
Proposition~\ref{prop:g1-levels}. For $\chi_\eps$, by \eqref{eq:character} and \eqref{eq:period-form},
$\alpha=-\eps\xi/2\pi$ and $\beta=-\eps\operatorname{Re}\tau\,\xi/2\pi+e/2$ with
$\xi=(\operatorname{Im}\tau)^{-1}e$, so $\beta-\tau\alpha=(\tfrac12+\tfrac{i\eps}{2\pi})e$. The rest is (a) and
Riemann's theorem on the zeros of the theta function.

(c) This is the forward half of (a), with Lemma~\ref{lem:degree}.
\end{proof}

Part (c) says what is lost without (H3). The eigenvectors are still sections, but of a bundle of higher
degree, cut down by conditions at the two ends that move with the level, and the levels can then no longer
be read from the theta divisor.

Most of this theorem is known. That the factorisation of a function of a
polynomial matrix reduces to a scalar Riemann problem on its spectral curve is a theorem that
\cite{AntipovSilvestrov2002,Antipov2014} attribute to Moiseev (1989), and we know it through their account (see
also~\cite{ShaninDoubravsky2012}). By that account it follows Chebotarev and Khrapkov for two by two matrices and rests on Zverovich's
theory~\cite{Zverovich1971}. That a homogeneous scalar problem of index $g-1$ has solutions exactly on
a translate of the theta divisor, at most $(g+1)/2$ of them, is in Zverovich's survey. For a sign symbol
minus a constant the coefficient of the scalar problem is constant on each sheet, and
Theorem~\ref{thm:exact}(a) is then a corollary of the two. For two chiral bands the condition is contained
in the solvability condition of Its, Mezzadri and Mo~\cite{ItsMezzadriMo2008}, who wrote the Wiener--Hopf
factors in theta functions, following Its, Jin and Korepin on the XY chain~\cite{ItsJinKorepin2005}. For two by two symbols on a torus the kernel of the Toeplitz operator, and
its dimension, were described by C\^amara and Malheiro~\cite{CamaraMalheiro2012}. The statement for $n$ bands we have
not seen written down.

The motion along a line is not new for two chiral bands either. In the determinant formula of Its, Mezzadri
and Mo (their eq.~(2.18)) the theta functions have the arguments $\beta(\lambda)\,\vec e\pm\tau/2$, with
$\beta(\lambda)=(2\pi i)^{-1}\log\big((\lambda+1)/(\lambda-1)\big)$ (their eq.~(2.13)), $\lambda$ the
spectral parameter and $\vec e$ a fixed vector of zeros and ones. On $\lambda=\tanh(\eps/2)$ one has
$(\lambda+1)/(\lambda-1)=-e^{\eps}$, so $\beta=\tfrac12-i\eps/2\pi$ modulo $1$. This is \eqref{eq:line} up to
the sign of $\eps$, which is immaterial for their product, an even function of $\beta$. Statement (b) adds
the line for more than two bands, and for two bands without the chiral symmetry, with its direction given by
the harmonic measure. At genus one, \eqref{eq:line} is
the condition found in the proof of Proposition~\ref{prop:g1-levels}, whose offset is compared with the
lattice below; this fixes the sign of $\eps$ in (b). The order of the zero along the line is at least the
multiplicity, and need not equal it.

The degree $g-1$ also limits how many independent sections, and so how many eigenvectors, one level can have.

\begin{corollary}[multiplicity]
\label{cor:clifford}
Under (H1), (H2), (H3) every level of $K$ has multiplicity at most $(g+1)/2$.
\end{corollary}

\begin{proof}
By Riemann--Roch, $\dim H^0(\mathcal M_\eps)-\dim H^1(\mathcal M_\eps)=0$, so a bundle of degree $g-1$ with a section is
special, and Clifford's theorem gives $\dim H^0\le(g-1)/2+1$.
\end{proof}

The bound is Zverovich's, and the hypothesis cannot be dropped. Take the interleaved
chains $H_N(z)=H_1(z^N)$ of Section~\ref{sec:criterion} with $H_1$ the nearest-neighbour chain
\eqref{eq:g1-chain}. Every level has multiplicity $N$ times that for $H_1$, which is one by
Proposition~\ref{prop:g1-levels}. The genus is $N$ or $N-1$, and $N>(g+1)/2$ for every $N\ge2$. So (H3)
must fail, and it does: $H_N$ is of the form \eqref{eq:onesided} with $R=N$, so that
$\deg\Lam^*(-\Dinf)=2N-2$ instead of $g-1$. For $N=2$ one sees it directly: $f=zE$ is holomorphic near the
fibre over $0$, and $f(H)=zH$ has the entry $-(t_1z+t_2/z)$. The curve of $H_2$ has genus one, and its
levels are double. ``Genus one, hence simple equidistant levels'' is false without (H3).

\subsection*{Genus one}

By Lemma~\ref{lem:curve}(iii), genus one means two bands and an inner half of genus zero. All statements
from here to the end of the section assume (H3). Let $y=E-\tfrac12\tr H$; the holomorphic differential is
$du=dp/y$. Put
\begin{equation}
A=\oint_{\Oe}du>0,\qquad B=2\operatorname{Im}\int_{\Oe}^{\Of}du>0\quad(\text{path inside the disc}),
\end{equation}
so that the period lattice is $\bbZ A+\bbZ\,iB$. By Proposition~\ref{prop:dtheta}(c),
\begin{equation}
d\theta=\frac{2\pi}{B}\,du,\qquad\theta_\pm'(p)=\pm\frac{2\pi}{B\sqrt{\Delta(e^{ip})}},\qquad
h(z)=B\,\big(H(z)-\tfrac12\tr H(z)\big).
\label{eq:g1-theta}
\end{equation}
The last relation is the weighted form, recovered with its prefactor: the leading symbol is $x$ times $B$
times the traceless part of $H$. On a torus the theta divisor is a point, and a line that meets it once meets it again at equal intervals of
$\eps$. So the levels are equidistant, and the chain enters through spacing and offset.

\begin{proposition}[levels at genus one]
\label{prop:g1-levels}
Assume (H1), (H2), (H3) and $g=1$. Let $\ell$ be a meromorphic section of $\Lam$ and
\begin{equation}
\Delta u=\sum_P\big(\dv\ell+\Dinf\big)(P)\,u(P)\ \in\ \bbC/(\bbZ A+\bbZ\,iB),
\end{equation}
the Abel sum of a divisor of degree zero. Then $\operatorname{Re}\Delta u\equiv A/2\pmod A$, every level is
simple, and the levels are exactly
\begin{equation}
\eps_k=s_0\Big(k+\frac{\operatorname{Im}\Delta u}{B}\Big),\quad k\in\bbZ,\qquad
s_0=\frac{2\pi B}{A}=\frac{(2\pi)^2}{\big|\oint\theta_+'\,dp\big|} .
\label{eq:g1-levels}
\end{equation}
The section is the same at all levels: $G_k=e^{i\eps_ku/B}\phi$ in the frame $\ell$, with one fixed
multivalued function $\phi$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:exact}(a), $\eps$ is a level if and only if the bundle $\mathcal M_\eps$ of degree zero is
trivial, and then the space of sections has dimension one and $\dv s=\Dinf$. So
$\phi:=e^{-i\eps\theta/2\pi}\ip{\ell}{\hv}$ is a multivalued meromorphic function with divisor
$\Dinf+\dv\ell$ and the multipliers of $\chi_\eps$: $e^{-i\eps A/B}$ round the empty oval, where
$\theta$ gains $2\pi A/B$, and $-1$ along the cycle with period $iB$, on which
$\operatorname{Re}\oint d\theta=0$ and $k=1$. On the torus a function with a divisor $\sum n_PP$ of degree
zero is
$e^{2\pi i\alpha u/A}\prod_P\vartheta_1(\pi(u-u_P)/A)^{n_P}$ with nome $e^{-\pi B/A}$, and its multipliers
under $u\to u+A$ and $u\to u+iB$ are $e^{2\pi i\alpha}$ and $e^{-2\pi\alpha B/A}e^{2\pi i\Delta u/A}$. The
second has modulus one, so $\alpha=-\operatorname{Im}\Delta u/B$. Matching the two multipliers gives
$\operatorname{Im}\Delta u\equiv\eps A/2\pi\pmod B$ and $\operatorname{Re}\Delta u\equiv A/2\pmod A$, that
is
\begin{equation}
\Delta u\equiv\Big(\frac12+\frac{i\eps}{2\pi}\Big)A\pmod{\bbZ A+\bbZ\,iB} .
\end{equation}
$T$ has infinitely many levels by Lemma~\ref{lem:T}(c), so the condition on the real part, which does not
contain $\eps$, holds; then every $\eps_k$ is a level. All the characters $\chi_{\eps_k}$ coincide, so
$\phi$ is the same function for all $k$.
\end{proof}

The proposition can be checked against Eisler's levels. The chain
\begin{equation}
H(z)=\begin{pmatrix}-\mu&-(t_1+t_2z)\\ -(t_1+t_2/z)&\mu\end{pmatrix},\qquad t_{1,2}=\frac{1\pm\delta}{2},
\label{eq:g1-chain}
\end{equation}
is the hopping chain with dimerisation $\delta$ and staggered potential $\mu$. Its curve
$E^2=\mu^2+t_1^2+t_2^2+t_1t_2(z+z^{-1})$ is branched at $z=0$ and $\infty$, at points $P_0$ and $P_\infty$,
and at $z_{\mathrm{in}}=-e^{-W}$ and $1/z_{\mathrm{in}}$ on the negative real axis. With
$\ell=(-(t_1+t_2/z),\,E+\mu)$,
\begin{equation}
\dv\ell=Q-2P_0-P_\infty,\qquad Q=(z=-t_2/t_1,\ E=-\mu),\qquad\Dinf=2P_\infty .
\end{equation}
Measure $u$ from $z_{\mathrm{in}}$. On the negative real axis between the branch points $E$ is real and
$du$ imaginary, and one finds that the empty oval is the line $\operatorname{Im}u=-B/4$, the filled oval
$\operatorname{Im}u=B/4$, $u(1/z_{\mathrm{in}})=iB/2$, $u(P_0)=A/2$, $u(P_\infty)=A/2+iB/2$, while $u(Q)$ is
imaginary. So $\Delta u=u(Q)+u(P_\infty)-2u(P_0)\equiv u(Q)+A/2+iB/2$, the condition on the real part
holds, and
\begin{equation}
\eps_k=s_0\Big(k+\frac12+\frac{\operatorname{Im}u(Q)}{B}\Big).
\label{eq:offset}
\end{equation}
In the four cases treated by Eisler the point $Q$ sits at a special place (Table~\ref{tab:offsets}), and
the offsets are those of his four families of levels. For the dimerised chain with hoppings $a<b$ and
$k=a/b$ one has $A=4\mathrm K(k)/b$, $B=4\mathrm K(k')/b$ and $s_0=2\pi\mathrm K(k')/\mathrm K(k)$ in terms
of complete elliptic integrals, which is his spacing. In the case he left open both parameters are present
and $Q$ is at a general place. For $(\delta,\mu)=(0.3,0.4)$: $A=8.2572$, $B=12.3861$, $s_0=9.42499$ and
$\operatorname{Im}u(Q)/B=0.142895$, so $\eps_k=9.42499\,(k+0.642895)$. On a block of 36 cells the thirteen
levels with $|\eps|<60$ belonging to one end agree with this to $2\times10^{-13}$.

\begin{table}[t]
\centering
\begin{tabular}{llll}
\toprule
chain & position of $Q$ & $\operatorname{Im}u(Q)$ & levels \\
\midrule
$\delta>0$, $\mu=0$ & $z_{\mathrm{in}}$ & $0$ & $s_0(k+\tfrac12)$ \\
$\delta<0$, $\mu=0$ & $1/z_{\mathrm{in}}$ & $B/2$ & $s_0\,k$ \\
$\delta=0$, $\mu>0$ & on the filled oval & $B/4$ & $s_0(k-\tfrac14)$ \\
$\delta=0$, $\mu<0$ & on the empty oval & $-B/4$ & $s_0(k+\tfrac14)$ \\
\bottomrule
\end{tabular}
\caption{The levels of the chain \eqref{eq:g1-chain} in the four cases of Eisler~\cite{Eisler2024}, from
\eqref{eq:offset}.}
\label{tab:offsets}
\end{table}

For the chain \eqref{eq:g1-chain} the operator itself can be found, and not only its levels. Since the section is the same at
all levels, $G_k=e^{i\eps_ku/B}\phi$, multiplication by $\eps_k$ is a derivative along $u$. On the curve
$d/du=E\,d/dp$, and on vectors $E$ acts as $H$ and $-i\,d/dp$ as the position. So $K$ must be $B$ times $H$ weighted by the
depth, plus a term of order zero, and the proposition finds that term.

\begin{proposition}[the operator of the dimerised, staggered chain]
\label{prop:g1-operator}
For the chain \eqref{eq:g1-chain} with $\delta$ and $\mu$ both allowed to be non-zero, and with $h_0$,
$h_{\pm1}$ the coefficients of $H(z)$,
\begin{equation}
K_{xx}=B\big[(x+\tfrac12)\,h_0+c\big],\qquad K_{x+1,x}=B\,(x+1)\,h_1,\qquad K_{xy}=0\ \ (|x-y|\ge2),
\label{eq:g1-K}
\end{equation}
with a real constant $c$: $c=0$ for $\mu=0$, and for $\mu\neq0$
\begin{equation}
c=\frac\mu2-\frac\mu B\ \mathrm{PV}\!\!\int_{-W}^{W}\frac{t_1\,d\eta}{|E(-e^{\eta})|\,(t_1-t_2e^{-\eta})} ,
\label{eq:g1-c}
\end{equation}
the integral running along the negative real axis, $z=-e^{\eta}$, between the two branch points, through
the pole at $Q$. That is, $K/B$ is the symmetrised product of $x+\tfrac12$ with $h$, plus $c$ times the
identity. In the site index $m=2x+1,2x+2$ this is $K=\tfrac B2\,\TBW+B(c-\tfrac\mu4)$, where $\TBW$ has the
hopping $-m\,t_1$ for odd $m$ and $-m\,t_2$ for even $m$ between the sites $m$ and $m+1$, and the diagonal
$(-1)^m\mu(m-\tfrac12)$.
\end{proposition}

The proof, in Appendix~\ref{app:g1-operator}, makes this precise. Completeness of the eigenvectors shows
that the resulting matrix is Hermitian, hence tridiagonal, and that it is $K$. The constant is read from an
expansion at $P_0$ and from the multiplier of $\phi$ along one cycle.

So in the case left open in~\cite{Eisler2024}, $K$ is exactly of range one and linear in the depth, its
eigenvectors are those of the weighted matrix $\TBW$, and it differs from $\tfrac B2\TBW$ by the multiple
$B(c-\mu/4)$ of the identity. For $\delta\mu=0$ this constant vanishes, and Eisler's result, which is exact
through a commuting tridiagonal matrix, is recovered. The proposition adds the case $\delta\mu\neq0$ only.
Indeed, for $\mu=0$, $c=0$. For $\delta=0$, $t_1=t_2$ and $(1-e^{-\eta})^{-1}=\tfrac12+\tfrac12\coth(\eta/2)$.
Since $|E(-e^{\eta})|$ is even in $\eta$, the odd part drops out of the principal value, and with
$\int_{-W}^{W}d\eta/|E|=B/2$ this gives $c=\mu/4$. Evaluating the logarithmic derivative of the theta product at
$P_0$ directly gives a second form,
\begin{equation}
c=\frac\mu2+\frac{2\pi q}{AB}-\frac{i\pi}{A}\,\frac{\vartheta_2'(i\pi q/A)}{\vartheta_2(i\pi q/A)},\qquad q=\operatorname{Im}u(Q),
\label{eq:g1-c-theta}
\end{equation}
with the nome $e^{-\pi B/A}$. The two forms agree to $10^{-11}$ at the parameter sets used below.

For $(\delta,\mu)=(0.3,0.4)$ the formula gives
$B(c-\mu/4)=-0.184536$ and the first diagonal element $K_{00}^{11}=-1.423148021$. The block of 36 cells
gives $-1.423148021$, against $-1.238612$ for $\tfrac B2\TBW$ alone, and the elements beyond nearest
neighbours are below $10^{-16}$ of the largest hopping. At the three parameter sets
$(\delta,\mu)=(0.3,0.4)$, $(0.4,-0.5)$ and $(0.2,0.7)$ the matrix elements of $K$ on the first six sites
agree with \eqref{eq:g1-K} and \eqref{eq:g1-c} to $2\times10^{-13}$.

For the dimerised chain with an imaginary staggered potential
Rottoli, Fossati and Calabrese~\cite{RottoliFossatiCalabrese2024} found numerically, on an interval,
an entanglement Hamiltonian compatible with the weighted form near the ends, and they name its analytic
derivation as open.

\section{What the lattice shows beyond the theorems}
\label{sec:observations}

The theorems fix $K$ on eigenvectors, and on wide packets up to terms of lower order than the depth
(Theorem~\ref{thm:loc}). The lattice shows more. It counts the levels. If each level occupies the
phase-space volume $2\pi$ on the graph of
Theorem~\ref{thm:main}, item 1, the number of levels with $0<\pm\eps_k\le L$ should be
\begin{equation}
N_\pm(L)=\frac{L}{4\pi^2}\sum_{O_j\subset O^{\pm}}\Big|\oint\theta_j'\,dp\Big|+o(L) .
\label{eq:density}
\end{equation}
The sum is the charge on one plate of the condenser of Section~\ref{sec:differential}, so the density of
levels would be proportional to its capacity. This is proved at genus one under (H3), by
\eqref{eq:g1-levels}. In general we have a sketch from Theorem~\ref{thm:loc}(c) by summation over
translates, without the uniform control of the errors. The densities fitted on the blocks are $0.2404$,
$0.2408$ and $0.3396$ for the chain of Section~\ref{sec:example} and the two chains \eqref{eq:species-M},
against $0.2403$, $0.2409$ and $0.3399$ from \eqref{eq:density}.

One case in which the law should set in late is weak coupling. Couple two otherwise independent species
with a strength $\lambda$. At
$\lambda=0$ the curve is reducible and Remark~\ref{rem:reducible} gives one law for each species. For small
$\lambda$ the two components are joined by necks of width of order $\lambda$, whose conformal modulus is of
order $\ln(1/\lambda)$, and one expects the potential to differ from the uncoupled one by terms of order
$1/\ln(1/\lambda)$, concentrated at the junctions. Then the limits $\lambda\to0$ and $x\to\infty$ do not
commute, the depth beyond which the coupled law is seen grows like $\ln(1/\lambda)$, and the constants of
Section~\ref{sec:loc} must diverge as $\lambda\to0$. This is a conjecture. So is the extension to the
harmonic chain: the construction carries over formally, with the constant $+e^{\eps}$ in place of
$-e^{\eps}$ on the collar of a filled oval, and we have not proved the theorems there.

Above all the lattice points to one question: what $K$ itself is. In Tables~\ref{tab:r2}, \ref{tab:sp2}
and~\ref{tab:sp3} the operator with matrix elements $\tfrac12(x+y+1)\,h_{x-y}$ has the slope of
$\langle K\rangle$ in depth. For
the chain \eqref{eq:g1-chain} this operator, plus a constant, is $K$ exactly
(Proposition~\ref{prop:g1-operator}). In the other chains $K$ minus the symmetrised leading symbol appears
to be bounded, to oscillate with the depth, and not to decay. The local slope of
Section~\ref{sec:example} is the sign of it: in the runs reported here it varies over the window by one to
two per cent, while the fitted slope agrees with the law to a few parts in a thousand. Such a term is
compatible with the theorem and averages out in the packets of Theorem~\ref{thm:loc}(c). The natural
candidates for its periods are those of the character, $(2\pi)^2/|\operatorname{Re}\oint_\gamma d\theta|$ in
$\eps$ (end of Section~\ref{sec:rep}), translated into depth by $\theta_j'$. We have not tested this.
Whatever the bounded part is, it need not be translation invariant: for the interleaved chains of
Section~\ref{sec:criterion} it depends on $x\bmod N$, exactly.

Whether in general $K$ is the symmetrised operator plus a bounded one, and what the bounded one is, is what
we would ask next. An answer would
give the entanglement Hamiltonian itself and not only its eigenvectors. It would show how much of the
picture of Bisognano and Wichmann survives on a lattice: a local temperature that depends on the direction
in the Brillouin zone and on the band, with corrections that remember the period lattice of the curve.

\appendix
\section{Proofs of Lemmas~\ref{lem:curve} and~\ref{lem:T}}
\label{app:lemmas}

\begin{proof}[Proof of Lemma~\ref{lem:curve}]
(i) $\partial_EF=-\tr\adj(H-E)$ and $\partial_zF=\tr(\adj(H-E)H')$. If the corank were two or more the
adjugate would vanish, and $P$ would be a singular point. The map $P\mapsto\Lam_P$ to projective space is
algebraic, hence extends to $\Sg$.
(ii) Over the circle all eigenvalues are real, so the whole fibre is fixed by $\sigma$. A coincidence of
two eigenvalues of a Hermitian matrix has corank two, which (i) excludes. So the $E_j(p)$ are distinct and
analytic.
(iii) The inner half-collar of each oval is connected. A component $A$ of the part over $|z|<1$ therefore
has a boundary made of whole ovals, and $A\cup\partial A\cup\sigma A$ is open and closed in $\Sg$, hence is
$\Sg$. The genus follows by gluing $\bSin$ to its mirror image along $n$ circles.
(iv) $\adj(H-E)=c\,r\ell$ with a function $c\neq0$, so $\partial_EF=-c\,\ip{\ell}{r}$ and
$\partial_zF=c\,\ell H'r$, and smoothness forbids that both vanish. Differentiating $(H-E)r=0$ along the
curve and applying $\ell$ gives $\ip{\ell}{r}\,dE=(\ell H'r)\,dz$. At a ramification point $dz$ vanishes to
order $e_P-1$ while $dE\neq0$ and $\ell H'r\neq0$; at other points nothing vanishes. The last sentence
holds because $H$ is Hermitian on the circle.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:T}]
(a) $1-T^2=\Pi-\Pi S\Pi S\Pi=\Pi S(1-\Pi)S\Pi$, using $S^2=1$. $Y$ is the norm-convergent sum of the blocks
$S_{x-y}$ with $x<0\le y$, each of trace norm at most $n\|S_{x-y}\|$, and
$\sum_{x<0\le y}\|S_{x-y}\|=\sum_{r\ge1}r\|S_{-r}\|<\infty$. For the weight, write $u=e^{\kappa'y}w$: the
kernel of $w\mapsto Yu$ is bounded by $C_\kappa e^{\kappa x}e^{-(\kappa-\kappa')y}$ on $x<0\le y$, which is
Hilbert--Schmidt for $\kappa'<\kappa<\kappa_0$. Hence $\ip{u}{Y^*Yu}\le M_0\|e^{-\kappa'x}u\|^2$.

(e) $n:=(1-\Pi)Sv$ is supported on $x<0$, so on the circle $\hn=(S-\nu)\hv$ with $\hv$ in the Hardy space
$H^2$ of the disc and $\hn$ in $H^2$ of the exterior, vanishing at infinity. For $|\nu|<1$ the matrix
$(S(z)-\nu)^{-1}=P_+/(1-\nu)-P_-/(1+\nu)$ is analytic and bounded on closed sub-annuli. The function
$(S-\nu)^{-1}\hn$ is analytic in $1<|z|<e^{\kappa_0}$ with boundary values $\hv$ on the circle. Seen from
the two sides, it and $\hv$ have the same Cauchy integral in the limit of radii tending to one, so they
are one analytic function. The same argument applied to $(S-\nu)\hv$ from inside continues $\hn$.

(b) Statement (e) is of no use here, because $(S\mp1)^{-1}$ does not exist. The argument is a boundary
uniqueness. Let $Tv=v$. Then $\|v\|=\|\Pi Sv\|\le\|Sv\|=\|v\|$, so $(1-\Pi)Sv=0$ and $Sv=v$, that is
$P_-(e^{ip})\hv(e^{ip})=0$ almost everywhere. Take a filled band $j$, which exists because $m\ge1$. On a
neighbourhood of the circle let $\ell_j(z)$ be a row of $\adj(H(z)-E_j(z))$ that is not identically zero.
It is analytic, spans $\Lam$ along a collar of $O_j$, and is proportional to $r_j^\dagger$ on the circle.
Put $f(z)=\ell_j(z)\hv(z)$ on an annulus $\rho<|z|<1$ on which $E_j(z)$ is analytic. As the radius tends to
one, $\hv$ converges in $L^2$ to its boundary values and $\ell_j$ converges uniformly, so $f$ tends to
$\ell_j\hv|_{|z|=1}=0$ in $L^2$. The Laurent coefficients $c_k$ of $f$ satisfy
$c_k\varrho^k=\int f(\varrho e^{ip})e^{-ikp}\,dp/2\pi\to0$, hence $c_k=0$ for all $k$ and $f\equiv0$. So the holomorphic
function $\ip{\ell}{\hv}$, defined near any point of $\Sin$ by a local frame $\ell$ of $\Lam$, vanishes on an
open set and therefore on the connected $\Sin$. At a generic $z$ of the disc the $n$ left eigenvectors span,
so $\hv\equiv0$. The value $-1$ is excluded in the same way with an empty band, which exists because
$m\le n-1$.

(c) $T$ is self-adjoint and $T^2$ is the identity minus a compact operator, so the spectrum of $T$ away
from $\pm1$ is discrete of finite multiplicity. The eigenspace of $T^2$ for the value one is
$\ker(T-1)\oplus\ker(T+1)=0$ by (b). The eigenvectors of the compact operator $1-T^2$, regrouped into
eigenvectors of $T$, are complete.

(d) $1-\nu_k^2=\cosh^{-2}(\eps_k/2)\ge e^{-|\eps_k|}$, and by the min--max principle the number of
eigenvalues of $1-T^2$ above $\lambda$ is at most that of $M_0e^{-2\kappa'x}$ on $\mathcal H_A$, which is
$n(\lfloor\ln(M_0/\lambda)/2\kappa'\rfloor+1)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:loc}(c)}
\label{app:packets}

Let $J=\theta_j'(I)/2\pi$, a compact interval that does not contain $0$, and
$c_k=\ip{\phi_{x_0}}{v_k}=\ip{\tau_{x_0}\phi_0}{v_k}$, since $v_k$ is supported on $x\ge0$. By completeness
(Lemma~\ref{lem:T}(c)), $m_{x_0}=\sum_k|c_k|^2\delta_{\eps_k/x_0}$ and
$\sum_k|c_k|^2=\|\phi_{x_0}\|^2\to1$. Fix $\eta'>0$ and call $k$ \emph{bad} if
$\dist(x_0/\eps_k,J)>2\eta'$; this includes $\eps_k=0$, the wrong sign, $|\eps_k|\gg x_0$ and
$|\eps_k|\ll x_0$.

\emph{One bad level.} On band $j$ the operator $D_k:=x_D-\eps_k\Theta$ acts on $e^{ipx_0}\tilde\chi$ as
$e^{ipx_0}(w+L)\tilde\chi$, with $w(p)=x_0-\eps_k\theta_j'(p)/2\pi$. For bad $k$ put
$W:=\inf_I|w|\ge2\eta'|\eps_k|$. An upper bound $|w|\lesssim|\eps_k|$ would be false when $|\eps_k|\ll x_0$.
What holds is
\begin{equation}
\sup_I|w|\le W+C|\eps_k|\le\Big(1+\frac{C}{2\eta'}\Big)W,\qquad
\sup_I|w^{(i)}|\le C_i|\eps_k|\le\frac{C_iW}{2\eta'}\quad(i\ge1).
\end{equation}
So, on functions supported in the support of $\chi$, multiplication by $w^{-1}$ costs $C_{\eta'}/W$ in
every $C^i$ norm, $N_w:=L\,w^{-1}$ maps $C^{i+1}$ to $C^i$ with norm $C_{\eta'}/W$, and $w+L$ maps $C^{i+1}$
to $C^i$ with norm $C_{\eta'}W$ (take $W\ge1$). With $Q:=w^{-1}\sum_{i<M}(-N_w)^i$ one has
$(w+L)Q=1-(-N_w)^M$, and by telescoping
\begin{equation}
(w+L)^mQ^m\chi=\chi-\sum_{i=1}^m(w+L)^{i-1}(-N_w)^MQ^{i-1}\chi=:\chi-\varrho_m .
\end{equation}
With $M=2m$, $\|Q^m\chi\|\le C_{m,\eta'}W^{-m}$ and $\|\varrho_m\|\le C_{m,\eta'}W^{-2m}$, the constants
involving finitely many derivatives of $\chi$. $D_k$ is symmetric on the vectors used and preserves band
$j$, so by Theorem~\ref{thm:loc}(a)
\begin{equation}
|c_k|\le\big|\ip{e^{ipx_0}r_jQ^m\chi}{D_k^mv_k}\big|+\|\varrho_m\|
\le C_{m,\eta'}(1+C_m)\,(2\eta'|\eps_k|)^{-m}\qquad(|\eps_k|\ge1/2\eta').
\end{equation}

\emph{The sum.} By Lemma~\ref{lem:T}(d), $\sum_{|\eps_k|\ge\Lambda_0}|\eps_k|^{N-2m}\le C\Lambda_0^{N+1-2m}$,
and $|\eps_k/x_0|^N\le|\eps_k|^N$ for $x_0\ge1$. The finitely many bad levels with $|\eps_k|<\Lambda_0$
belong to fixed vectors of $\ell^2$, for which
$|c_k|\le\|1_{x\ge x_0/2}v_k\|+\|1_{x<x_0/2}\tau_{x_0}\phi_0\|\to0$. Choose $\Lambda_0$ large and then $x_0$
large.

\emph{Good levels.} A good $k$ has $x_0/\eps_k$ within $2\eta'$ of $J$, so $\eps_k/x_0$ lies within
$O(\eta')$ of $\{1/\vartheta:\vartheta\in J\}=h_j(I)$. Choose $\eta'$ small in terms of $\eta$. This proves
\eqref{eq:loc-c}, and the statements on $f(K/x_0)$ follow from it. \qed

\section{Proof of Proposition~\ref{prop:g1-operator}}
\label{app:g1-operator}

\emph{The derivative along $u$.} By Proposition~\ref{prop:g1-levels}, $G_k=e^{i\eps_ku/B}\phi$, so with a
prime for $d/du$, $\eps_kG_k=-iB\,[G_k'-(\phi'/\phi)G_k]$. Since $\tr H=0$, $d/du=E\,d/dp$, and
$E\ip{\ell}{w}=\ip{\ell}{Hw}$, $-i\partial_p\hv=\widehat{xv}$. Hence
\begin{equation}
\eps_k\,\ip{\ell}{\hv_k}=B\,\ip{\ell}{H\,\widehat{xv_k}}+B\,\ip{-i\ell'+i(\phi'/\phi)\ell}{\hv_k} .
\label{eq:g1-step}
\end{equation}
The last term is $\ip{\ell}{\mathsf R\hv_k}$ for a matrix function $\mathsf R(z)$, the same for all $k$,
defined by $m'=i\,m\,\mathsf R$ with $m:=\ell/\phi$. Indeed the map $\hv\mapsto-i\phi\,\ip{m'}{\hv}$ is linear
over functions of $z$. Moreover $m$ is a frame of $\Lam$ over $\Sg^\circ$ without zeros or poles, because
$\dv\phi=\Dinf+\dv\ell$, and $d/du$ preserves holomorphy. Then Lemma~\ref{lem:inversion} applies. So $\mathsf R$
is holomorphic on $\bbC^*$ and meromorphic at $0$, and
$\eps_k\hv_k=B(H\,\widehat{xv_k}+\mathsf R\,\hv_k)$.

\emph{The matrix is $K$.} $\mathsf R$ is holomorphic at $0$: $H\,\widehat{xv_k}$ is, because
$\widehat{xv_k}$ vanishes there, and the values $\hv_k(0)$, the first components of a complete set, span
$\bbC^2$. Write $\mathsf R=\sum_{r\ge0}\mathsf R_rz^r$ and $\mathsf M_{xy}=B[h_{x-y}\,y+\mathsf R_{x-y}]$ for
$x,y\ge0$. Each row of $\mathsf M$ is finite, and $\mathsf Mv_k=\eps_kv_k$. For basis vectors $e_x,e_y$, by
completeness,
$\ip{e_x}{\mathsf Me_y}=\sum_k\ip{\mathsf M^\dagger e_x}{v_k}\ip{v_k}{e_y}=\sum_k\eps_kv_k(x)v_k(y)^\dagger$,
and the sum converges absolutely, both factors being square-summable in $k$. The right side goes into its
adjoint when $x$ and $y$ are exchanged, so the matrix $\mathsf M$ is Hermitian. Since $\mathsf M_{xy}=0$ for
$y-x\ge2$, it is tridiagonal: $\mathsf R_r=0$ for $r\ge2$, $\mathsf R_1=h_1$ (from
$h_1\,y+\mathsf R_1=(h_{-1}(y+1))^\dagger$), and $\mathsf R_0$ is Hermitian; it is real, because the chain
and with it $T$ and $K$ are. Now $\mathsf Me_y$ is a finite vector and
$\ip{v_k}{\mathsf Me_y}=\eps_k\ip{v_k}{e_y}$, so $\sum_k\eps_k^2|\ip{v_k}{e_y}|^2=\|\mathsf Me_y\|^2$ is finite:
$e_y$ lies in the domain of $K$, and $Ke_y=\mathsf Me_y$. This gives $K_{xx}=B(h_0x+\mathsf R_0)$ and
$K_{x+1,x}=B\,h_1(x+1)$.

\emph{The term of order zero.} It remains to find $\mathsf R_0$ from $m'=i\,m\,\mathsf R$ at $P_0$. In the
coordinate $w$ with $z=w^2$ one has $E=t_*/w+O(w)$ with $t_*=\sqrt{t_1t_2}$,
$d/du=(it_*/2)(1+O(w^2))\,d/dw$, $\phi=w^{-2}(\phi_0+\phi_1w+\dots)$, and, with $f_1=\phi_1/\phi_0$,
$m=\phi_0^{-1}\big(-t_2+t_2f_1w+\dots,\ t_* w+(\mu-t_* f_1)w^2+\dots\big)$. Writing
$\mathsf R_0=\big(\begin{smallmatrix}a&b\\b&d\end{smallmatrix}\big)$ and comparing coefficients: the second
component at order $w^0$ gives $-t_2b=t_*^2/2$, so $b=-t_1/2$; the first at order $w^0$ gives
$a=-t_* f_1/2$; the second at order $w^1$ gives $t_*(\mu-t_* f_1)=b\,t_2f_1+d\,t_*$, so $d=a+\mu$. Hence
$\mathsf R_0=\tfrac12h_0+c$ with $c=a+\mu/2=\mu/2-t_*f_1/2$.

\emph{The constant.} For $\mu=0$ the chain has the chiral symmetry: the sign function, and with it $T$ and
the odd function $K=2\operatorname{artanh}T$ of it, anticommute with the diagonal matrix of signs
$(-1)^m$ in the site index, so the diagonal of $K$ vanishes and $c=0$. Let $\mu\neq0$. The function
$\phi'/\phi$ is the logarithmic derivative of the theta product in the proof of
Proposition~\ref{prop:g1-levels}. It is single-valued, an elliptic function with simple poles at $Q$,
$P_\infty$ and $P_0$ and the residues $1$, $1$ and $-2$ in $u$, by the divisor of $\phi$. Two functions with
such poles are at hand: $E$, with the residue $-2i$ at $P_0$ (from the expansion just used) and $2i$ at
$P_\infty$; and $(E-\mu)/(t_1+t_2/z)$, which is holomorphic at $P_0$, where it vanishes, and has the residue
$-2i/t_1$ at $Q$ (there $E-\mu=-2\mu$ and $(t_1+t_2/z)'=-iEt_2/z=-i\mu t_1$) and $2i/t_1$ at $P_\infty$.
Therefore
\begin{equation}
\frac{\phi'}{\phi}=C-iE+\frac{it_1}{2}\,\frac{E-\mu}{t_1+t_2/z}
\label{eq:g1-logder}
\end{equation}
with a constant $C$. At $P_0$ the left side is $(it_*/2)(-2/w+f_1+O(w))$ and the right side is
$-it_*/w+C+O(w)$, so $f_1=-2iC/t_*$ and $c=\mu/2+iC$.

The constant $C$ is fixed by the multiplier of $\phi$ along one cycle. Let $\gamma_0$ run along the negative
real axis, $z=-e^{\eta}$, from $\eta=-W$ to $\eta=W$ on the sheet $E>0$ and back on the sheet $E<0$. There
$du=-i\,d\eta/E$, the period of $\gamma_0$ is $-2i\int_{-W}^{W}d\eta/|E|=-iB$, and along it $\phi$ has the
multiplier $-1$ (Proposition~\ref{prop:g1-levels}), so that
$\oint_{\gamma_0}(\phi'/\phi)\,du\equiv i\pi\pmod{2\pi i}$. The point $Q$ lies on $\gamma_0$, on the sheet
$E=-\mu$. Passing it on one side or the other and using \eqref{eq:g1-logder}, where on the two sheets the
last two terms, times $du$, are
$\big[-1+\tfrac12t_1(1\mp\mu/|E|)/(t_1-t_2e^{-\eta})\big]d\eta$,
\begin{equation}
-iBC-\mu\ \mathrm{PV}\!\!\int_{-W}^{W}\frac{t_1\,d\eta}{|E(-e^{\eta})|\,(t_1-t_2e^{-\eta})}\pm i\pi\equiv i\pi\pmod{2\pi i} .
\end{equation}
The principal value is real, and $c=\mu/2+iC$ is real because $\mathsf R_0$ is Hermitian. So the multiples
of $i\pi$ cancel, and $c$ is given by \eqref{eq:g1-c}. \qed

\section{How the numbers were obtained}
\label{app:values}

The program that produces the numbers accompanies the source. Numbers called ``lattice'' are numerical
evidence.

\begin{table}[!ht]
\centering
\begin{tabular}{ccccccc}
\toprule
band & $p_0/\pi$ & $2\pi/\theta'(p_0)$ & lattice & law & weighted & centres \\
\midrule
1 & 0   & 3.235  & 3.3187  & 3.3193  & 3.3496  & 26 \\
1 & 0.4 & 8.559  & 8.4612  & 8.5290  & 7.2226  & 8 \\
1 & 0.8 & 12.682 & 12.6022 & 12.6361 & 10.2395 & 4 \\
2 & 0   & 6.560  & 6.5639  & 6.5712  & 6.8962  & 12 \\
2 & 0.4 & 8.908  & 8.8840  & 8.9151  & 10.8040 & 8 \\
2 & 0.8 & 12.516 & 12.4503 & 12.4693 & 15.5708 & 4 \\
\bottomrule
\end{tabular}
\caption{As Table~\ref{tab:r2}, for the two coupled species of \eqref{eq:species-M}; block of 84 cells. The
empty bands are numbered by increasing energy. Numerical.}
\label{tab:sp2}
\end{table}

\begin{table}[!ht]
\centering
\begin{tabular}{ccccccc}
\toprule
band & $p_0/\pi$ & $2\pi/\theta'(p_0)$ & lattice & law & weighted & centres \\
\midrule
1 & 0   & 3.200 & 3.2697 & 3.2699 & 2.7516  & 22 \\
1 & 0.4 & 8.061 & 8.0147 & 8.0420 & 6.5105  & 8 \\
2 & 0   & 6.534 & 6.6086 & 6.5741 & 6.7202  & 10 \\
2 & 0.4 & 9.406 & 9.3898 & 9.4046 & 9.8176  & 6 \\
3 & 0   & 7.373 & 7.4110 & 7.4131 & 10.1369 & 9 \\
3 & 0.4 & 9.972 & 9.9798 & 9.9725 & 13.7384 & 5 \\
\bottomrule
\end{tabular}
\caption{As Table~\ref{tab:r2}, for the three coupled species of \eqref{eq:species-M}; block of 76 cells. At
$p_0=0.8\pi$ fewer than four packet centres lie inside the window and no slope is quoted. Numerical.}
\label{tab:sp3}
\end{table}

We begin with the differential. For the chiral chains of Sections~\ref{sec:example} and~\ref{sec:criterion},
with $F(z,E)=\prod_b(E^2-E_b^2)$, the differentials $E^{2k}\cos(jp)\,dp/\partial_EF$ with $j$ and $k$ in
the range in which they are holomorphic at the ends span the holomorphic differentials that are real on
the ovals and even under $p\to-p$. The symmetry $E\to-E$ maps the inner half of the curve to itself and
exchanges filled and empty ovals, so $\omega\to1-\omega$, and the conditions of
Proposition~\ref{prop:dtheta}(c) become: $\operatorname{Im}\theta=\pi/2$ at every point inside the circle
where $E=0$ (and over $z=0$ when that point is fixed by the symmetry), starting from $\operatorname{Im}\theta=0$ on an empty oval, and
$\operatorname{Im}\theta$ single-valued at the ramification points of $z$ inside the circle. The integrals
are taken along radial paths, with the sheets followed by continuity. The linear system has 3, 5 and 10
equations for 2, 3 and 6 unknowns in the three chains and is solved by least squares; its rank equals the
number of unknowns, and the residuals are below $10^{-7}$, $10^{-7}$ and $10^{-5}$. In double precision they cannot be much
smaller, because a branch point known to rounding accuracy is an end point of each integral. The
positivity of $\theta'$ on the empty bands, which was not imposed, holds (minimum $1.25$, $0.48$, $0.46$).
The density-matched prefactor of the weighted Hamiltonian is the $c_{\mathrm w}$ with
$\sum_b\oint c_{\mathrm w}\,dp/E_b=\sum_b\oint\theta_b'\,dp$, sums over the empty bands: $4.8549$, $2.2327$ and
$2.0575$. For the three-band chain \eqref{eq:three-band} the integrals in \eqref{eq:three-band-theta} are
done in the $E$-plane, and $t_4$ is the root of $N(E_0)=0$.

Now the lattice. For a chiral symbol the sign function is
$S(z)=\big(\begin{smallmatrix}0&U\\U^\dagger&0\end{smallmatrix}\big)$ with $U=Q(Q^\dagger Q)^{-1/2}$. On a
block of $L$ cells of the infinite chain, $T$ has the off-diagonal block $t=(U_{x-y})_{0\le x,y<L}$, and
the levels $\pm\eps_i$ and eigenvectors follow from the singular values $\nu_i=\tanh(\eps_i/2)$ and singular
vectors of $t$. The coefficients $U_r$ are computed by the trapezoidal rule on the circle with enough
points for the stated precision, and the eigenvalue problem for $1-tt^T$ is solved with 150 decimal digits
(140 for the genus-one chain, where the block matrix of $T$ is diagonalised directly), since
$1-\nu^2\approx4e^{-\eps}$. A block has two ends. Levels below $0.8\,(L/2)\min_ph(p)$ belong to modes that
do not reach the middle, and only packets whose expectation of $K$ lies below this bound are used. Packets
are Gaussian, $\psi_x\propto e^{-ip_0x}\exp(-(x+\tfrac12-d)^2/4\sigma^2)$ with $\sigma=3$ and the
polarisation of the band at $p_0$, centred at $d=5,6,\dots$; the slope is that of a straight line fitted to
$\langle K\rangle$ against the mean position. Because the polarisation is fixed, such a packet is not made
of one band only, which is a second reason for the comparison in the same packets
(Section~\ref{sec:example}). The point value $2\pi/\theta'(p_0)$ is listed for orientation only.

The windows are short for the steep slopes, so the last digits of those rows depend on the window, and the
root mean squares over the rows are quoted in Section~\ref{sec:criterion} to one digit. For the
genus-one chain \eqref{eq:g1-chain} the block has 36 cells, and the matrix elements of $K$ on its first six sites are
rebuilt from all levels and eigenvectors of the block.

% =============================================================================
% Backmatter: References
% =============================================================================

\end{document}